\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{certificate}{Certificate}
\newcommand{\Dg}{\mathcal D}          % nonzero digits
\newcommand{\e}{\mathrm e}
\newcommand{\Sw}{\mathcal S}          % zero-free words divisible by 2^m
\newcommand{\Ms}{\mathcal M}
\newcommand{\Z}{\mathbb Z}
\newcommand{\vfive}{\nu_5}
\title{Powers of two without a decimal zero}
\author{Bogdan Dumitru}
\date{}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\hypersetup{hidelinks,pdftitle={Powers of two without a decimal zero},
  pdfauthor={Bogdan Dumitru}}
\begin{document}
\maketitle

\begin{abstract}
The 86 conjecture asserts that $2^n$ has a decimal zero for every $n>86$. We prove that any interval of $X$ consecutive exponents contains $O(X^{0.90977})$ exponents $n$ for which $2^n$ has no decimal zero, improving the previous exponent $\log_{10}9\approx0.95424$. The bound holds for $q2^n$, uniformly in the positive integer $q$.

We also show that, for $k\ge2$, the longest minimal digit blocks that produce a zero after $k$ doublings for every incoming carry have one more digit than $9\cdot2^k$. For integers $d\ge1$ we determine the least $K$ such that the last $K$ digits of $2^{4a^d+r}$ contain a zero for all sufficiently large $a$ and all $r\in\{0,1,2,3\}$: it is $13$ if $100\mid d$ and $39$ if $5^{37}\mid d$ but $4\nmid d$, and no such $K$ exists otherwise. Further results concern digit statistics above a prescribed ending and the dimension of exceptional real multipliers.

Exhaustive enumeration shows that exactly $36$ exponents $0\le n\le10^{13}$ give a zero-free power of two, the largest being $86$. The conjecture remains open.
\end{abstract}

\section{Introduction}\label{sec:intro}

Call a positive integer \emph{zero-free} if none of its decimal digits is zero. The largest known zero-free power of two is $2^{86}=77371252455336267181195264$. The 86 conjecture asserts that $2^n$ has a decimal zero for all $n>86$. Trigg's 1979 account credits Ondrejka with reporting the cutoff $86$ in 1961 and lists the $36$ known zero-free exponents, including $0$~\cite{trigg}. Earlier records appear in OEIS A007377 and in MathWorld~\cite{oeis,mathworld}. Section~\ref{sec:numerics} gives the list and verifies its completeness through $10^{13}$.

For an interval $I$ of nonnegative integers, let $Z(I)$ count the exponents $n\in I$ for which $2^n$ is zero-free. We bound $Z(I)$ in terms of the length of $I$, uniformly in its starting point.
\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that for every $X\ge 1$ and every interval $I$ of $X$ consecutive nonnegative integers,
\[
 Z(I)\le C\,X^{0.90977}.
\]
\end{theorem}

\begin{theorem}\label{thm:mult}
For every integer $q\ge 1$ and every interval $I$ of $X$ consecutive nonnegative integers, the number of $n\in I$ such that $q\,2^n$ has no decimal digit $0$ is at most $C\,X^{0.90977}$, with the constant $C$ of Theorem~\ref{thm:main}.
\end{theorem}

Yi Yu~\cite[Theorem~1]{yiyu} proves an $O(X^{\log_{10}9})$ estimate for zero-free decimal integers $A M^{P(n)}$ with $A\ge1$, $M\ge2$ and a nonconstant integer polynomial $P$ that is nonnegative on the interval. The constant is uniform in $A$, the interval position and the lower coefficients of $P$. For $M=2$ and $P(n)=n$, Theorems~\ref{thm:main} and~\ref{thm:mult} improve the exponent from $0.95424\ldots$ to $0.90977$. For $q2^{a+dt}$, Corollary~\ref{cor:apcount} gives a separate bound of $O(X^{0.93454})$ for $0\le t<X$, uniform in the positive integers $q,d$ and the nonnegative integer $a$.

The proof counts exponents for which a long block of trailing digits is zero-free. The period of these digits exceeds the interval length, so we split the block in half and average a Fourier estimate over bands of frequencies. Related splittings occur in Han Yu's work on the ternary problem of Erd\H{o}s and in work of Banaji and Yu~\cite{erdos,narkiewicz,banajiyu,hanyu}. Thaler and Ullberg study multipliers and digit restrictions in the ternary problem. Ullberg uses reciprocal phases and affine carry estimates~\cite{thaler,ullberg}. Noda gives matrix recursions for weighted decimal endings of powers of two~\cite{noda}. A companion paper~\cite{oddigits} applies related trailing-digit methods to powers of two with few odd decimal digits.

A zero-free power also restricts the digits of earlier powers. For $0\le k\le n$, multiply a block of $2^{n-k}$ by $2^k$ and add the carry from the digits to its right. If $2^n$ is zero-free, all digits in the corresponding positions must be nonzero. Two blocks can each meet this requirement and fail it where they overlap. For $k=5$ the blocks $315$ and $151$ give the outputs $111$ and $832$ with incoming carries $31$ and $0$, respectively. Their overlap $3151$ always produces a zero. The last four digits of $32\cdot3151+c$ range from $0832$ to $0863$ as $c$ runs from $0$ to $31$.

Section~\ref{sec:doubling} classifies the forbidden blocks that become allowed when either end digit is deleted. Any finite list of allowed blocks with prescribed admissible carries occurs in powers of two if we leave suitable gaps between the blocks (Theorem~\ref{thm:realize}). Restrictions at different doubling steps can also force a zero. Theorem~\ref{thm:multitime} constructs arbitrarily large families of such conditions in two adjacent columns. Deleting any one condition allows both final digits to be nonzero in actual powers of two. To prove the conjecture by this approach one would need to find an obstruction in the doubling history of each sufficiently large power and check the remaining finite range.

For some families of exponents, a fixed number of trailing digits suffices to force a zero. Theorem~\ref{thm:poly} determines when this happens for $4a^d+r$ as $a$ grows, uniformly in $r=0,1,2,3$. The least such degree is $100$. When no fixed test suffices, the family contains powers with arbitrarily long zero-free endings, even with specified words farther to the left (Corollary~\ref{cor:polyprescribe}).

For unrestricted powers, Schroeppel constructed arbitrarily long endings of ones and twos in \emph{HAKMEM}, Item 57~\cite{HAK}. Khovanova discusses the enumeration of zero-free endings~\cite{khovanova}. Wu preserves successive decimal endings along suitable subsequences~\cite{wu}. Z\"obelein studies blocks above a fixed ending and repeated blocks when the decimal digits are restricted to powers of two~\cite{zoebelein,zoebstructure}. In a different base, Abram and Lagarias use carry automata to analyze intersections of multiplicative translates of a digit-restricted set~\cite{abram}. Kopra develops local multiplication rules in positional bases~\cite{kopra}.

Testing a long ending can miss many zeros. Let $j$ be the greatest even integer at most $(11/8)\log_5X$. In any interval of $X$ consecutive nonnegative exponents, at least $cX^{0.90998}$ exponents give powers with a zero but none in their last $j$ digits, for some absolute $c>0$ and all sufficiently large $X$ (Corollary~\ref{cor:deepfirst}). Since $0.90998>0.90977$, the test eventually misses more powers containing a zero than the total number of zero-free powers allowed by Theorem~\ref{thm:main}.

A shorter prescribed ending leaves enough exponents to study the digits above it. For fixed $0<\kappa<1$, Section~\ref{sec:conditional} treats each attainable ending of length $\lfloor\kappa\log_5X\rfloor$ separately. It bounds the fraction of exponents for which the frequency of a given word in a higher window differs from the frequency under independent uniform digits by more than a prescribed tolerance.

For real $t>0$, Section~\ref{sec:real} determines the Hausdorff dimension of the set of $t$ for which $\lfloor t2^n\rfloor$ is zero-free infinitely often. We also determine the dimension when we require this for infinitely many pairs of consecutive exponents. When the full decimal expansion of $t2^n$ must be zero-free infinitely often, we obtain an upper bound on the dimension.

The Lean~4 formalization of selected results has a companion \href{https://github.com/bogdan27182/zero-free-powers-of-two}{GitHub~repository}.

\section{The counting theorem}\label{sec:counting}

\subsection{Notation}
Let $\Dg=\{1,\dots,9\}$ and $e(x)=\e^{2\pi i x}$. For a prime $p$, write $\nu_p(x)$ for the $p$-adic valuation, normalized by $\nu_p(p)=1$. A \emph{$j$-digit word} is an integer in $[0,10^j)$ written with exactly $j$ digits, padded with leading zeros. It is \emph{zero-free} if all $j$ digits lie in $\Dg$. Put
\[
 \Sw_m=\{a\in[0,10^m): a \text{ is a zero-free $m$-digit word and } 2^m\mid a\},\qquad E_m=|\Sw_m|,
\]
with $\Sw_0=\{0\}$. A zero-free word in $\Sw_m$ ($m\ge1$) ends in $2,4,6$ or $8$, so it is prime to $5$ and has an inverse modulo every power of $5$. We write $P_j=4\cdot 5^{j-1}$ and use $\overline{y}$ or $y^{-1}$ for inverses in $\Z/5^r\Z$ and $\Z/2^r\Z$ as appropriate. Division by $2$ or $5$ in a residue ring always means multiplication by the inverse when the other prime is the modulus.

\subsection{Periodicity of the last digits}
\begin{lemma}\label{lem:period}
Let $j\ge1$. The integer $2$ has order $P_j$ modulo $5^j$. For $n\ge j$ the residue $2^n\bmod 10^j$ depends only on $n\bmod P_j$, and as $n$ runs through $P_j$ consecutive integers $\ge j$ it runs exactly once through the set $U_j$ of multiples of $2^j$ in $[0,10^j)$ that are prime to $5$.
\end{lemma}
\begin{proof}
$2$ has order $4$ modulo $5$ and $\nu_5(2^4-1)=1$, so by the lifting-the-exponent lemma its order modulo $5^j$ is $4\cdot5^{j-1}$. For $n\ge j$ we have $2^n\equiv0\pmod{2^j}$, and the claim follows from the Chinese remainder theorem.
\end{proof}

We call a $j$-digit word an \emph{attainable ending} if it occurs as the last $j$ digits of $2^n$ for arbitrarily large $n$. By Lemma~\ref{lem:period} these words are precisely the elements of $U_j$. For $n\ge4j$ we have $2^n\ge16^j>10^j$, so all $j$ positions are present. If $2^n$ is zero-free, so is the $j$-digit word $2^n\bmod10^j$. Writing
\[
 T_j(I)=\#\{n\in I:\ n\ge j,\ 2^n\bmod 10^j\in\Sw_j\},
\]
we therefore have, for every interval $I$,
\begin{equation}\label{eq:ZT}
 Z(I)\le 4j+T_j(I\cap[4j,\infty)).
\end{equation}

For comparison, take $j=\lfloor\log_5 X\rfloor\ge1$. Since $X/P_j$ is bounded, any $X$ consecutive exponents above $j$ meet at most a bounded number of full or partial periods. Each contributes at most $E_j$. Certificate~\ref{cert:lambda} below gives $E_j\ll\lambda^j$, so \eqref{eq:ZT} yields $Z(I)\ll X^{\log_5\lambda}\ll X^{0.93454}$. Replacing $\lambda$ by $9/2$ in this argument would require a sharper asymptotic estimate for the full-period counts. Noda~\cite{noda} formulates a related question.

\subsection{Fourier expansion on the period}
The proof of Theorem~\ref{thm:main} tests about $1.378\log_5X$ trailing digits. Their period $P_j$ is then much longer than the interval of $X$ exponents, so the count in the interval is not determined by full-period counts. We estimate it through the Fourier expansion of the indicator of zero-free endings on one period.

Let $\varphi:\Z/P_j\Z\to\{0,1\}$ be defined by $\varphi(n)=1$ if and only if $2^n\bmod 10^j\in\Sw_j$, for any representative $n\ge j$. For an interval $I'\subset[j,\infty)$ of length at most $X$,
\[
 T_j(I')=\sum_{k\bmod P_j}\widehat\varphi(k)\sum_{n\in I'}e(kn/P_j),\qquad
 \widehat\varphi(k)=\frac1{P_j}\sum_{n\bmod P_j}\varphi(n)e(-kn/P_j).
\]
The term $k=0$ is $|I'|E_j/P_j$. For $k\ne0$, represented with $|k|\le P_j/2$,
\begin{equation}\label{eq:kernel}
 \Bigl|\sum_{n\in I'}e(kn/P_j)\Bigr|\le \min\Bigl(X,\frac{P_j}{2|k|}\Bigr).
\end{equation}

Since $2$ generates $(\Z/5^j\Z)^\times$, for each $k$ there is a unique character $\chi_k$ of $(\Z/5^j\Z)^\times$ with $\chi_k(2^i)=e(ki/P_j)$, and $k\mapsto\chi_k$ is a bijection onto the character group. For $n\ge j$ write $2^n=2^j y_n$ with $y_n\equiv 2^{n-j}\pmod{5^j}$. By Lemma~\ref{lem:period}, as $n$ runs over a period, $2^n\bmod10^j$ runs over $U_j$ and $y_n$ over the units, and $2^n\bmod 10^j$ is zero-free if and only if it lies in $\Sw_j$. Hence
\[
 \widehat\varphi(k)=\frac{e(-kj/P_j)}{P_j}\,\overline{\chi_k}(2^{-j})\sum_{x\in\Sw_j}\overline{\chi_k}(x),
 \qquad |\widehat\varphi(k)|=\frac{|S(\overline{\chi_k})|}{P_j},\quad S(\chi):=\sum_{x\in\Sw_j}\chi(x).
\]

We group the frequencies by the conductor of $\chi_k$, the least power of five through which the character factors. Within each group we can express the bound \eqref{eq:kernel} in terms of the period at that conductor.
\begin{lemma}\label{lem:conductor}
Choose a nonzero centered representative $k$ modulo $P_j$ and put $l=j-\nu_5(k)$, where $\nu_5(k)\le j-1$. Then $\chi_k$ has conductor $5^l$. Writing $k=5^{j-l}k'$, the map $k\mapsto k'$ identifies the $k$ of conductor $5^l$ with the nonzero centered representatives $k'$ modulo $P_l$ for which $5\nmid k'$ (use the same tie convention at $P_l/2$), and $P_j/(2|k|)=P_l/(2|k'|)$.
\end{lemma}
\begin{proof}
The subgroup $1+5^i\Z$ of $(\Z/5^j\Z)^\times$ ($1\le i\le j$) is generated by $2^{P_i}$, and $\chi_k(2^{P_i})=e(k/5^{j-i})$. Hence $\chi_k$ is trivial on it if and only if $5^{j-i}\mid k$. The least such $i$ is $l$. Dividing $k$ and $P_j$ by $5^{j-l}$ gives $k'$ and $P_l$, preserving the centered range and the ratio in \eqref{eq:kernel}.
\end{proof}

\subsection{Bounds for the digit operators}\label{sec:certs}
To estimate $S(\chi)$ we will split a decimal word into two halves. The lower half fixes a residue class for the upper half, and each digit of the upper half contributes a factor to a Fourier sum. We first bound the number of words in a class and the resulting Fourier weights.

Put $K(x)=\bigl|\sum_{d=1}^9 e(dx)\bigr|=\bigl|1+2\sum_{d=1}^4\cos 2\pi d x\bigr|$, and for $m\ge0$, $z\in\Z$ and $t\in[0,1)$,
\[
 W_m(z,t)=\prod_{i=1}^m \frac{K\bigl((z+t)/10^i\bigr)}{10}, \qquad W_0=1.
\]
For each integer $h$ we have $|\sum_{v\in\Dg^m}e(hv/10^m)|=10^m W_m(h,0)$, where $v\in\Dg^m$ means a zero-free $m$-digit word. For $z=z_1+10^w z_2$ with $0\le z_1<10^w$, the weights satisfy
\begin{equation}\label{eq:Wfactor}
 W_{w+m}(z,t)=W_w(z_1,t)\,W_m\bigl(z_2,(z_1+t)/10^w\bigr).
\end{equation}

\paragraph{Fibres.} For $m\ge0$ and a $2$-adic integer $v$ let $f_m(v)$ be the number of zero-free $m$-digit words congruent to $v$ modulo $2^m$. Removing the units digit gives $f_{m+1}=\mathsf Tf_m$ with the positive operator $(\mathsf Tg)(v)=\sum_{d\in\Dg,\ d\equiv v\ (2)}g((v-d)/10)$. In particular $E_m=f_m(0)$.

\begin{certificate}[fibres]\label{cert:lambda}
$f_{12}(v)\le\lambda f_{11}(v)$ for all $v$, and $f_{12}(v)\ge\lambda_- f_{11}(v)$ for all $v$, where
\[
 \lambda=\tfrac{61396890}{13643749}=4.5000014\ldots,\qquad \lambda_-=\tfrac{61396851}{13643749}.
\]
\end{certificate}
\begin{proof}
Starting with $f_0=1$, the recurrence for $\mathsf T$ gives one period of $f_{m+1}$ from one period of $f_m$, since $(v-d)/10$ modulo $2^m$ equals $5^{-1}(v-d)/2$ modulo $2^m$. Over $0\le v<4096$ the minimum and maximum of $f_{12}(v)/f_{11}(v)$ occur at $v=10$ and $2058$, respectively. Both denominators equal $13\,643\,749$, and the numerators are $61\,396\,851$ and $61\,396\,890$.
\end{proof}
Applying the positive operator $\mathsf T$ repeatedly gives $f_{m+1}\le\lambda f_m$ for $m\ge11$. Absorbing the first twelve values of $m$ into the constant gives $f_m(v)\le C\lambda^m$ uniformly in $v$. Put $\alpha=\lambda/5$. Then $E_j/P_j\le C\alpha^j$.

\paragraph{The digit transfer operator.} Let $(Lg)(t)=\frac1{10}\sum_{d=0}^9 K(\frac{d+t}{10})\,g(\frac{d+t}{10})$ on bounded functions on $[0,1)$. Then $\sum_{0\le z<10^m}W_m(z,t)=(L^m\mathbf 1)(t)$.

\begin{certificate}[$L^1$ norm]\label{cert:rho}
There is a piecewise constant function $g$ on $[0,1)$ with $0<\inf g\le\sup g<\infty$ and $Lg\le\rho\, g$, where $\rho=1.8377$. Hence $\sup_t(L^m\mathbf1)(t)\le C\rho^m$.
\end{certificate}

\paragraph{Frequencies in one class modulo a power of $5$.} For $c\in\Z/5^d\Z$ and $t\in[0,1)$ put $H_d(c,t)=\sum_{0\le h<10^d,\ h\equiv c\ (5^d)}W_d(h,t)$.

\begin{certificate}[one residue class]\label{cert:h0}
$H_d(0,0)\le h_0^d$ for all $d$, with $h_0=1.05$.
\end{certificate}
\begin{proof}
In fact $H_d(c,t)\le1$ for every $c,t$. Write $\sum_{j=-4}^4 e(jx)=A(x)+B(x)$, separating the even and odd indices. Both sums are real, and translation by $1/2$ reverses the sign of $B$ alone. Hence
\[
 K(x)+K(x+1/2)=|A+B|+|A-B|=2\max(|A|,|B|)\le10.
\]
The two possible units digits of $h$ differ by five. By \eqref{eq:Wfactor} their weights sum to at most one, and each leaves a single residue class modulo $5^{d-1}$ for the remaining digits. Induction from $H_0=1$ proves the claim.
\end{proof}

\paragraph{Affine sums.} For $m\ge0$, a $2$-adic integer $v$, $\alpha_0\in\Z_5$, $\beta\in\Z_5^\times$ and $t\in[0,1)$ define
\[
 F_m(v,\alpha_0,\beta,t)=\sum_{\substack{a\in\Dg^m\\ a\equiv v\ (2^m)}}\ \sum_{\substack{0\le z<10^m\\ z\equiv \alpha_0-\beta a\ (5^m)}}W_m(z,t).
\]
\begin{certificate}[affine sums]\label{cert:eta}
There is a constant $C_F\le 4.602$ such that $F_m(v,\alpha_0,\beta,t)\le C_F\,\eta^m$ for all $m\ge 0$ and all parameters, where $\eta=1.6978$.
\end{certificate}
Replacing each digit $d$ of $a$ by $10-d$ sends $a$ to $C_m-a$, where $C_m=10(10^m-1)/9$. Thus
\[
 F_m(v,\alpha_0,\beta,t)=F_m(C_m-v,\alpha_0-\beta C_m,-\beta,t).
\]
Appendix~\ref{app:certs} proves Certificates~\ref{cert:rho} and~\ref{cert:eta} by bounding the action of each operator on a positive step function. The symmetry above allows us to consider slopes only up to sign.

\subsection{Reduction of a character sum}
For a character of conductor greater than $5^s$, the character on the upper $s$ digits becomes an additive phase. Its frequency depends on the inverse of the lower word modulo a power of five. We keep this dependence in the sum $\Ms_r$ below so that we can average over frequencies later.

Let $j=2s$ and let $\chi$ have conductor $5^l$ with $s<l\le 2s$. Put $d=2s-l$ and $r=l-s=s-d$, so $0\le d<s$ and $1\le r\le s$. For $u$ a unit modulo $5^r$, $c\in\Z/5^r\Z$ and $t\in[0,1)$ define
\[
 \Ms_r(u,c,t)=\sum_{a\in\Sw_r}\ \sum_{\substack{0\le z<10^r\\ (z+c)a\equiv u\ (5^r)}}W_r(z,t),
\]
and $\Ms_0=1$.

\begin{proposition}\label{prop:split}
Let $\chi=\overline{\chi_k}$ with $k=5^dk'$ of conductor $5^l$ as above. There is a unit $D$ modulo $5^r$, depending only on $s$ and $d$, such that with $u\equiv Dk'\pmod{5^r}$,
\[
 |S(\chi)|\le 5^s\,M_d\sum_{\substack{0\le w<10^d\\ 5^d\mid w}}W_d(w,0)\ \Ms_r\Bigl(u,\ c_w,\ \frac{w}{10^d}\Bigr),
 \qquad c_w\equiv 2^{-d}\,\frac{w}{5^d}\pmod{5^r},
\]
where $M_d=\max_v f_d(v)\le C\lambda^d$.
\end{proposition}

\begin{proof}
\emph{Character on the upper half.} By the lifting-the-exponent lemma $2^{P_s}=1+5^s\omega$ with $5\nmid\omega$. Since $2s\ge l$, $(1+5^s z)(1+5^s z')\equiv 1+5^s(z+z')\pmod{5^l}$, and $(1+5^s\omega)^i\equiv 1+5^s i\omega$. Thus $1+5^sz\equiv 2^{P_s i}$ with $i\equiv z\overline\omega$, and from $\chi_k(2^{P_s i})=e(ki/5^{s})$ we get
\[
 \chi(1+5^sz)=e\bigl(-c z/5^r\bigr),\qquad c\equiv k'\overline{\omega}\pmod{5^r}.
\]

\emph{Splitting the word.} Write $x\in\Sw_{2s}$ as $x=a+10^s v$ with $a$ the lower $s$ digits and $v\in\Dg^s$. Then $a\in\Sw_s$, and $2^{2s}\mid x$ if and only if $v\equiv \kappa(a):=-(a/2^s)\,\overline{5^s}\pmod{2^s}$. Since $x\equiv a(1+10^s\bar a v)\pmod{5^{l}}$,
\[
 S(\chi)=\sum_{a\in\Sw_s}\chi(a)\sum_{\substack{v\in\Dg^s\\ v\equiv\kappa(a)\ (2^s)}}e\Bigl(-\frac{c\,2^s\bar a\,v}{5^r}\Bigr).
\]
Detecting the congruence with additive characters modulo $2^s$, the inner sum equals
\[
 2^{-s}\sum_{m\bmod 2^s}e\Bigl(-\frac{m\kappa(a)}{2^s}\Bigr)\sum_{v\in\Dg^s}e\Bigl(\frac{h_m v}{10^s}\Bigr),
 \qquad h_m\equiv -c\,2^s\bar a\,2^s 5^{s-r}+5^s m\pmod{10^s}.
\]
As $m$ varies, $h_m$ runs once through the $2^s$ residues $h\bmod 10^s$ in one class modulo $5^s$, namely those with $5^d\mid h$ and $(h/5^d)\,a\equiv\gamma\pmod{5^r}$, where $\gamma\equiv -4^s c$. Hence
\[
 |S(\chi)|\le 5^s\sum_{a\in\Sw_s}\ \sum_{\substack{0\le h<10^s,\ 5^d\mid h\\ (h/5^d)a\equiv\gamma\ (5^r)}}W_s(h,0).
\]

\emph{The lowest $d$ frequency digits.} Write $h=w+10^dz$ with $0\le w<10^d$, $0\le z<10^r$, and $a=a_1+10^r a_2$ with $a_1$ the lower $r$ digits. Then $5^d\mid h$ if and only if $5^d\mid w$. Also $h/5^d=w/5^d+2^d z$ and $a\equiv a_1\pmod{5^r}$, with $a_1\in\Sw_r$. The congruence becomes $(z+c_w)a_1\equiv u\pmod{5^r}$ with $u\equiv 2^{-d}\gamma$ and $c_w$ as stated. By \eqref{eq:Wfactor}, $W_s(h,0)=W_d(w,0)W_r(z,w/10^d)$. Finally, for fixed $a_1$ the condition $2^s\mid a$ puts $a_2\in\Dg^d$ in one class modulo $2^d$, which has at most $M_d$ elements. This gives the bound with $u\equiv -2^{-d}4^s\overline\omega\,k'$, so $D=-2^{-d}4^s\overline{\omega}$.
\end{proof}

\subsection{Continuation lemma and averaging}

Once the lower $w$ digits of each word are fixed, the reciprocal constraint in $\Ms_{w+m}$ becomes affine in the next $m$ digits whenever $m\le w$. This lets us use Certificate~\ref{cert:eta} in blocks of increasing length.

\begin{lemma}\label{lem:extend}
Let $w\ge1$ and $1\le m\le w$. For every unit $u$ modulo $5^{w+m}$, $c$ and $t$,
\[
 \Ms_{w+m}(u,c,t)\le C_F\,\eta^m\,\Ms_w(u\bmod 5^w,c,t).
\]
\end{lemma}
\begin{proof}
Write $a=a_1+10^wa_2$ and $z=z_1+10^wz_2$ with $a_1,z_1$ the lower $w$ digits. Then $a\in\Sw_{w+m}$ if and only if $a_1\in\Sw_w$ and $a_2\in\Dg^m$ with $a_2\equiv -(a_1/2^w)\overline{5^w}\pmod{2^m}$. Since $2w\ge w+m$, we have $10^{2w}\equiv0$ and so $a^{-1}\equiv a_1^{-1}-10^wa_1^{-2}a_2\pmod{5^{w+m}}$. The condition $(z+c)a\equiv u$ is $z\equiv ua^{-1}-c$. Modulo $5^w$ it reads $(z_1+c)a_1\equiv u$, and given this, it is equivalent to
\[
 z_2\equiv \alpha_0-\beta a_2\pmod{5^m},\qquad \beta\equiv u a_1^{-2},\quad \alpha_0\equiv \overline{2^w}\,\frac{u a_1^{-1}-c-z_1}{5^w}.
\]
By \eqref{eq:Wfactor} the sum over $(a_2,z_2)$ for fixed $(a_1,z_1)$ equals $W_w(z_1,t)\,F_m(v,\alpha_0,\beta,(z_1+t)/10^w)$ with $v$ the required class of $a_2$. Certificate~\ref{cert:eta} completes the proof.
\end{proof}

\begin{corollary}\label{cor:extend}
There is $K_0$ such that for $0\le b\le r$, all units $u$ modulo $5^r$, $c$ and $t$,
\[
 \Ms_r(u,c,t)\le C(1+r)^{K_0}\,\eta^{r-b}\,\Ms_b(u\bmod5^b,c,t).
\]
\end{corollary}
\begin{proof}
For $b\ge1$ apply Lemma~\ref{lem:extend} with widths $b,\min(2b,r),\min(4b,r),\dots$. There are at most $1+\log_2 r$ steps, each costing $C_F$. For $b=0$ use $\Ms_1\le \sum_{a\in\Sw_1}\sum_{z<10}W_1(z,t)\le 4\cdot 9$ and continue from width one.
\end{proof}

\begin{lemma}[averaging over $u$]\label{lem:average}
For $b\ge0$, all $c$ and $t$,
\[
 \sum_{u\in(\Z/5^b\Z)^\times}\Ms_b(u,c,t)\le E_b\,(L^b\mathbf1)(t)\le C(\lambda\rho)^b.
\]
\end{lemma}
\begin{proof}
Each pair $(a,z)\in\Sw_b\times[0,10^b)$ satisfies $(z+c)a\equiv u$ for at most one unit $u$.
\end{proof}

\subsection{Summation over frequencies}

\begin{proposition}\label{prop:discrepancy}
Let $j=2s$, $L_X=\log_5X$, and suppose $L_X<j<2L_X$. Put $g=\alpha\rho/\eta$. For every interval $I'\subset[j,\infty)$ of length at most $X$,
\[
 \bigl|T_j(I')-|I'|E_j/P_j\bigr|\le C(1+j)^{K_0+2}\,(5\eta)^{s}\,g^{\,j-L_X}.
\]
\end{proposition}

\begin{proof}
\emph{Small conductors.} For $l\le s$ we use $|\widehat\varphi(k)|\le E_j/P_j\le1$ and \eqref{eq:kernel}. Summing $P_l/(2|k'|)$ over $1\le|k'|\le P_l/2$ gives $O(lP_l)$, so all $l\le s$ together contribute $O(s5^s)$.

\emph{Large conductors.} Fix $l\in(s,2s]$, so $d=2s-l$, $r=s-d$. By Lemma~\ref{lem:conductor}, \eqref{eq:kernel} and Proposition~\ref{prop:split}, the contribution of conductor $5^l$ is at most
\[
 \frac{5^sM_d}{P_j}\sum_{\substack{w<10^d\\5^d\mid w}}W_d(w,0)\sum_{\substack{|k'|\le P_l/2\\5\nmid k'}}\min\Bigl(X,\frac{P_l}{2|k'|}\Bigr)\Ms_r\bigl(Dk',c_w,w/10^d\bigr).
\]
Let $H=\max(1,\lfloor P_l/X\rfloor)$ and $b=\min(r,\lfloor\log_5H\rfloor)$. Split the $k'$ into the central range $1\le|k'|\le H$ and the dyadic ranges $2^iH<|k'|\le2^{i+1}H$, on each side. There are $O(1+l)$ ranges, each a set of at least $H\ge5^b$ consecutive integers, and on each range the product of its length with the maximum of the kernel is $O(P_l)$. Extend the last range to its full length by positivity of the summands. On a range $J$ of consecutive integers with $|J|\ge 5^b$, the residues $Dk'\bmod5^b$ take each value at most $2|J|/5^b$ times, so by Corollary~\ref{cor:extend} and Lemma~\ref{lem:average}
\[
 \sum_{k'\in J,\,5\nmid k'}\Ms_r(Dk',c_w,t)\le C(1+r)^{K_0}\eta^{r-b}\,\frac{2|J|}{5^b}\,C(\lambda\rho)^b
 \le C'(1+r)^{K_0}|J|\,\eta^{r}g^{b}.
\]
Summing over ranges and over $w$ with Certificate~\ref{cert:h0}, and using $M_d\le C\lambda^d=C(5\alpha)^d$ and $P_l/P_j=5^{-d}$, the contribution of conductor $5^l$ is
\[
 \ll (1+j)^{K_0+1}\,5^s\,(5\alpha)^d5^{-d}h_0^d\,\eta^{s-d}g^b=(1+j)^{K_0+1}(5\eta)^s\Bigl(\frac{h_0\alpha}{\eta}\Bigr)^dg^b.
\]
Since $P_l\asymp5^l$ and $l=j-d$, we have $\log_5H\ge j-L_X-d-O(1)$, and $j-L_X-d<s-d=r$ because $j<2L_X$. Hence $b\ge\max(0,j-L_X-d)-O(1)$. After removing the common factor $(1+j)^{K_0+1}$, the bound for $d\le j-L_X$ is $\ll(5\eta)^sg^{j-L_X}(h_0/\rho)^d$, using $\alpha/(\eta g)=1/\rho$. For $d>j-L_X$ it is at most $(5\eta)^s(h_0\alpha/\eta)^{j-L_X}=(5\eta)^sg^{j-L_X}(h_0/\rho)^{j-L_X}$. The tail over $d>j-L_X$ is geometric with ratio $h_0\alpha/\eta<1$, and the earlier range has ratio $h_0/\rho<1$. Restoring the common factor, the sum over $d$ is $\ll(1+j)^{K_0+1}(5\eta)^sg^{j-L_X}$.

Finally $5^s\le(5\eta)^sg^{j-L_X}$, because $j-L_X<s$, $g<1$ and $\eta g=\alpha\rho>1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}
For large $X$, put $L_X=\log_5X$ and let $j$ be the greatest even integer at most $(51/37)L_X$. Then $L_X<j<2L_X$. Apply Proposition~\ref{prop:discrepancy} to $I'=I\cap[4j,\infty)$. Since $|I'|\le X$ and $E_j/P_j\le C\alpha^j$, inequality \eqref{eq:ZT} gives
\[
 Z(I)\le 4j+CX\alpha^j+C(1+j)^{K_0+2}(5\eta)^{j/2}g^{\,j-L_X}.
\]
Writing $j=tL_X+O(1)$ with $t=51/37$, we obtain $X^{\theta_1+o(1)}$ and $X^{\theta_2+o(1)}$ for the last two terms, where
\[
 \theta_1=1+t\log_5\alpha=0.9097658\ldots,\qquad \theta_2=\tfrac t2\log_5(5\eta)+(t-1)\log_5 g=0.9097042\ldots,
\]
both strictly below $0.90977$. The gap absorbs the polynomial in $j$ and the effect of rounding $j$. Equivalently, the required inequalities are
\[
 \alpha^{5100000}<5^{-333851},\qquad (5\eta)^{5100000}g^{2800000}<5^{6732298},
\]
which follow from the rational enclosures in Appendix~\ref{app:certs}. \qed

\begin{remark}
The proof tests $j\approx1.378\log_5 X$ trailing digits. Parseval gives
$\sum_{k\ne0}|S(\chi_k)|^2=P_jE_j-E_j^2$. Further improvement could come from cancellation in the signed sum before taking absolute values in Proposition~\ref{prop:split}.
\end{remark}

\begin{corollary}\label{cor:deepfirst}
Let $j$ be the greatest even integer at most $(11/8)\log_5X$. In every interval of $X$ consecutive nonnegative exponents, at least $cX^{0.90998}$ powers have a decimal zero and have no zero in their last $j$ digits, for all sufficiently large $X$ and an absolute $c>0$.
\end{corollary}
\begin{proof}
The lower inequality in Certificate~\ref{cert:lambda} and positivity give $E_j/P_j\gg(\lambda_-/5)^j$. Removing the exponents below $4j$ leaves at least $X-4j$ exponents. Apply Proposition~\ref{prop:discrepancy} to this remaining interval. With $t=11/8$ the main term has exponent at least $1+t\log_5(\lambda_-/5)>0.90998$. The discrepancy has exponent $\tfrac t2\log_5(5\eta)+(t-1)\log_5g<0.90752$, up to a power of $\log X$. Subtract the $O(X^{0.90977})$ whole zero-free powers from Theorem~\ref{thm:main}. The remaining powers all contain a zero to the left of the last $j$ digits.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mult} for integer multipliers}
If $5\mid q$, then $q2^n$ ends in zero for $n\ge1$. Otherwise, for large $X$ let $j$ be the greatest even integer at most $(51/37)\log_5X$, as in the proof of Theorem~\ref{thm:main}. By Lemma~\ref{lem:period} we can choose $h\ge0$ with $2^h\equiv q\pmod{5^j}$. For $n\ge j$ the integers $q2^n$ and $2^{n+h}$ are divisible by $2^j$ and congruent modulo $5^j$, so they have the same last $j$ digits.

Put $I'=(I\cap[4j,\infty))+h$. For $n\in I$ with $n\ge4j$, the product $q2^n$ has at least $j$ digits. If it is zero-free, then $n+h$ contributes to $T_j(I')$. Consequently
\[
 \#\{n\in I:q2^n\text{ is zero-free}\}\le 4j+T_j(I').
\]
Since $I'\subset[j,\infty)$ and $|I'|\le X$, Proposition~\ref{prop:discrepancy} gives the same estimate as in Theorem~\ref{thm:main}, uniformly in $h$. A common absolute constant covers both bounds, including bounded $X$ by the trivial estimate $X$. \qed

\subsection{Powers with few zeros on a progression}

\begin{proposition}\label{prop:few}
There is an absolute $c>0$ such that for integers $a\ge0$ and $d\ge1$ with $5\nmid d$, the number of exponents $a+dt$, $0\le t<X$, for which $2^{a+dt}$ has at most $c\log X$ decimal zeros is $O(X^{0.91032})$. The implied constant is uniform in $a,d$.
\end{proposition}
\begin{proof}
Prescribe a set of $h$ positions in the last $j=2s$ digits to be zero and require all other positions there to be nonzero. No power of two ends in zero, so we may exclude the units position. The lower word in the splitting argument is still a unit modulo five. We record the effect of fixing the other zeros on the estimates above.

In a run of ordinary digits the binary-fibre operator has norm at most $C\lambda^m$ over $m$ steps, by Certificate~\ref{cert:lambda}. At a prescribed zero there is at most one choice. Dividing the run at its prescribed positions gives at most $C_1^{h+1}\lambda^m$ across $m$ positions. This applies both to the principal coefficient and to $M_d$ in Proposition~\ref{prop:split}, where the subscript $d$ denotes the difference between $j$ and the exponent of five in the conductor. In the higher input word each prescribed zero replaces one exponential digit sum by $1$ in the Fourier product. Consequently the corresponding frequency weight is $1/10$. In the proof of Certificate~\ref{cert:h0}, the two allowed frequency digits then have total weight $2/10\le h_0$.

For the reciprocal constraint use Corollary~\ref{cor:extend} starting at width one and increasing the width by a factor of at most two at each step. Within each continuation block the constraint is affine with unit slope. At an ordinary string of length $m$ the positive transfer operator has supremum norm at most $C_F\eta^m$ by Certificate~\ref{cert:eta}. At an affected position there are at most five lower digits and two frequency digits per lower digit, each of weight at most $9/10$. Its norm is at most $9$, whether the lower digit is fixed or the Fourier weight is replaced. Across all blocks there are $O(\log(j+1))$ original strings and at most $h$ additional breaks. The resulting bound is the unprescribed one with an additional factor $C_2^{h+1}(1+j)^{O(1)}$. This argument uses a supremum over the entering parameters at every break.

On the progression the kernel frequency at conductor $5^\ell$ becomes $dk'$ modulo $P_\ell$. Multiplication by $d$ has fibres of size at most four. If $\ell\ge2$ then $5\nmid dk'$, so the image avoids zero. The sum of the kernel over this conductor is therefore $O(\ell P_\ell)$ by the harmonic bound. At $\ell=1$ at most three additional frequencies can map to zero. Since the indicator is nonnegative, each contributes at most $X$ times the principal coefficient. Use the proof of Proposition~\ref{prop:discrepancy} with $b=0$ at every conductor. For defect $v=j-\ell<s$, its contribution, after the common factors above, is at most $(5\eta)^s(h_0\alpha/\eta)^v$. This is summable in $v$. Small nonresonant conductors contribute $O(s5^s)$. Thus for a fixed choice of the positions, and for exponents at least $4j$, the upper bound is
\[
 C_3^{h+1}(1+j)^{O(1)}
       \bigl(X\alpha^j+(5\eta)^{j/2}\bigr).
\]
Choose the even integer $j$ nearest to $\log X/\log(\sqrt{5\eta}/\alpha)$. With this choice the two terms in parentheses have the same order $X^\theta$, where
\[
 \theta=\frac{\log\sqrt{5\eta}}{\log(\sqrt{5\eta}/\alpha)}=0.91031234\ldots .
\] The sum of $\binom{j}{h}C_3^{h+1}$ for $h\le c\log X$ costs at most $X^{O(c\log(1/c))+o(1)}$ for small $c$, by $\binom{j}{h}\le(ej/h)^h$ for $h\ge1$. Choose $c$ using the strict gap below $0.91032$. The $O(j)$ small exponents can be restored once after this sum.
\end{proof}

\section{The structure of doubling}\label{sec:doubling}

Fix $k\ge1$ and put $M=2^k$. If $x$ is a nonnegative integer and $p$ is the $j$-digit block of $x$ occupying the decimal positions $i,i+1,\dots,i+j-1$ (counted from $0$ at the units), then the block of $Mx$ in the same positions is
\[
 (Mp+c)\bmod 10^j,\qquad c=\bigl\lfloor M\,(x\bmod10^i)/10^i\bigr\rfloor\in[0,M),
\]
and the carry passed upward is $\lfloor (Mp+c)/10^j\rfloor$. Every $c\in[0,M)$ occurs for suitable lower digits once $10^i\ge M$.

\begin{definition}
A $j$-digit word $p$ is \emph{allowed at depth $k$} if $(Mp+c)\bmod10^j$ is zero-free for some $c\in[0,M)$, and \emph{forbidden} otherwise. A forbidden word is \emph{minimal} if both words obtained by deleting its first or its last digit are allowed.
\end{definition}

Thus if $2^N$ is zero-free, every block of $2^{N-k}$ whose positions lie below the number of digits of $2^N$ is allowed at depth $k$ (padding $2^{N-k}$ with leading zeros where necessary). Write $R_j=(10^j-1)/9$ for the repunit, the smallest zero-free $j$-digit word, and $g_j=\gcd(M,10^j)=2^{\min(k,j)}$. Let
\[
 r=\min\{j:\ R_j\ge M\},\qquad s=\min\{j\ge1:\ R_j+g_j\ge M\}.
\]
Then $r$ is the number of decimal digits of $9\cdot 2^k$.

\begin{theorem}\label{thm:width}
Every forbidden word contains a forbidden block of at most $s+1$ consecutive digits, and there is a minimal forbidden word of length $s+1$. Moreover $s=r$ for every $k\ge2$, so the longest minimal forbidden word at depth $k\ge2$ has $\#\mathrm{digits}(9\cdot2^k)+1$ digits. At $k=1$ the maximum is $2$.
\end{theorem}

\begin{theorem}\label{thm:classes}
Let $k\ge2$, $T=10^r$ and $u=R_r-M$. Every word with fewer than $r$ digits is allowed. An $r$-digit word $A$ is forbidden if and only if $B:=MA\bmod T\le u$. An $(r+1)$-digit word $10A+d$ is minimal forbidden if and only if
\[
 B>u\qquad\text{and}\qquad u<(10B+Md)\bmod 10T<T.
\]
\end{theorem}

\begin{theorem}[realization]\label{thm:realize}
Fix $k$, and a finite list of pairs $(p_1,c_1),\dots,(p_n,c_n)$, where $p_i$ is a word and $c_i\in[0,M)$ makes $(Mp_i+c_i)\bmod 10^{|p_i|}$ zero-free. There are infinitely many $N$ such that $2^{N}$ contains the blocks $p_1,\dots,p_n$, in this order from the units upward and separated by spacers whose lengths depend only on $k$ and the $|p_i|$, with the carry entering $p_i$ over $k$ doublings equal to $c_i$, and such that $2^{N+k}$ has no zero among its digits from the units up to the top of the image of $p_n$.
\end{theorem}

\begin{remark}
Deleting an end digit of an allowed word leaves an allowed word, with a suitable carry. To decide whether several overlapping words can occur together, it therefore suffices to apply Theorems~\ref{thm:width} and~\ref{thm:classes} to the single word they form. Theorem~\ref{thm:realize} treats words separated by spacers and prescribes their order and incoming carries. It does not let the spacer lengths be chosen freely, and it controls the digits of $2^{N+k}$ only up to the top of the image of $p_n$. A zero may still occur in a higher position.
\end{remark}

\subsection{Gaps between zero-free words}
\begin{lemma}\label{lem:gaps}
Let $j\ge1$. The maximal run of consecutive non-zero-free $j$-digit words containing $0$ is $[0,R_j)$. Every other maximal run has length at most $R_{j-1}$ ($R_0=0$), and $10^j-1$ is zero-free.
\end{lemma}
\begin{proof}
A zero-free word has all digits at least $1$, so it is at least $R_j$, which is itself zero-free. A run not containing $0$ therefore lies in $[R_j,10^j)$. It cannot pass a word $e99\cdots9$, which is zero-free, so all its members share the leading digit $e\ge1$, and their lower $j-1$ digits form a run of non-zero-free $(j-1)$-digit words. By induction on $j$ every such run has length at most $R_{j-1}$.
\end{proof}

As $c$ ranges over $[0,M)$ the output of $p$ ranges over the cyclic interval of length $M$ starting at $Mp\bmod10^j$. By Lemma~\ref{lem:gaps}, $p$ is forbidden exactly when this interval lies in a run of words containing a zero. A cyclic interval containing $10^j-1$ is never of this kind.

\begin{proof}[Proof of the first part of Theorem~\ref{thm:classes}]
If $j<r$ then $R_j<M$ and $R_{j-1}<M$, so no run has length $M$ and every $j$-digit word is allowed. At $j=r$ the runs other than $[0,R_r)$ have length at most $R_{r-1}<M$, so $A$ is forbidden exactly when $[B,B+M-1]\subset[0,R_r)$, that is, $B\le u$.
\end{proof}

\subsection{The carry lemma and closure}
\begin{lemma}\label{lem:samecarry}
Let $p$ be an $s$-digit word. If $c\in[0,M)$ makes $(Mp+c)\bmod10^s$ zero-free, then $\lfloor(Mp+c)/10^s\rfloor=\lfloor Mp/10^s\rfloor$.
\end{lemma}
\begin{proof}
Let $q=\lfloor Mp/10^s\rfloor$ and $\varrho=Mp-q10^s$. Since $g_s$ divides $M$ and $10^s$, it divides $\varrho$, so $(q+1)10^s-Mp\ge g_s$. If $Mp+c\ge(q+1)10^s$, the output is at most $Mp+c-(q+1)10^s\le M-1-g_s<R_s$ (if a further multiple of $10^s$ is passed the output is smaller still), so it is not zero-free.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:width}, closure]
A block of an allowed word is allowed, using the carry it receives, which lies in $[0,M)$. Conversely let $x$ have $n+1\ge s+2$ digits, all of whose $(s+1)$-digit windows are allowed, and assume by induction that the word $y$ formed by its lower $n$ digits is allowed with a carry $c_y$. The top window $w$ of $x$ consists of its leading digit $\delta$ followed by the top $s$ digits $p$ of $y$, and let $c_w$ make $w$'s output zero-free. In both histories the block $p$ has zero-free output, so by Lemma~\ref{lem:samecarry} the carry passed from $p$ to $\delta$ is $\lfloor Mp/10^s\rfloor$ in both. Hence with carry $c_y$ the output of $x$ consists of the zero-free output of $y$ and the same top digit as in $w$'s history, which is nonzero. Consequently every forbidden word has a forbidden window of length at most $s+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:width}, $s=r$ for $k\ge2$]
Since $R_j+g_j\le R_{j+1}$, we have $r-1\le s\le r$. Suppose $s=r-1=:j$. As $r\le k$ (because $R_k\ge2^k$), $g_j=2^j$, and $R_j<2^k\le R_j+2^j$. Multiplying by $9/2^j$ and using integrality, $5^j\le9\cdot2^{k-j}\le5^j+8$. If $k-j\ge3$ the middle term is divisible by $24$, while $5^j\equiv1$ or $5\pmod{24}$, so no multiple of $24$ lies in $[5^j,5^j+8]$. If $k-j\in\{0,1,2\}$ the middle term is $9$, $18$ or $36$, and the only solution is $j=k=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:width}, sharpness, and of Theorem~\ref{thm:classes}]
For $k=1$, $r=2$, $s=1$, and the word $00$ is forbidden while $0$ is allowed. Let $k\ge2$, so $s=r$, and put $T=10^r$, $u=R_r-M$, $B_0=10^{r-1}-2^{r-1}$. Then $2^r\mid B_0$ and $\gcd(M,T)=2^r$, so there is an $r$-digit $A$ with $MA\equiv B_0\pmod T$. Failure of the defining inequality of $s$ at $r-1$ gives $u<R_r-R_{r-1}-2^{r-1}=B_0$. The word $10A$ has output interval starting at $10B_0=T-5\cdot2^r$, and $10B_0+M-1<T+R_r=R_{r+1}$ because $M\le R_r$, so it is forbidden. Its prefix $A$ has start $B_0>u$ and its suffix has start $10B_0>u$, both below $T$, so both are allowed. This proves sharpness.

For the $(r+1)$-digit words $10A+d$, the output of the full word starts at $Q=(10B+Md)\bmod10T$, since $10MA\equiv10B\pmod{10T}$, and the suffix starts at $Q\bmod T$. If $Q<T$, the full interval lies below $T+M\le R_{r+1}$, so the word is forbidden, and its suffix is allowed exactly when $Q>u$. If $Q\ge T$ and the full interval does not wrap modulo $10T$, every carry making the suffix zero-free makes the whole output zero-free, the leading digit being $\lfloor (Q+c)/T\rfloor\ge1$. An interval that wraps contains the zero-free word $10T-1$. Combined with the prefix condition $B>u$ this gives the characterization.
\end{proof}

\begin{remark}
At $k=3$ we have $M=8$, $r=2$ and $u=3$. The forbidden pairs are the multiples of $25$, namely $00,25,50,75$. For a triple $x=10A+d$, the inequality $3<8x\bmod1000<100$ gives $x\equiv1,\ldots,12\pmod{125}$. Excluding forbidden prefixes $A$ leaves the $60$ words congruent modulo $250$ to one of $10,11,12,126,\ldots,137$. Thus $137$ is forbidden although $13$ and $37$ are allowed.

At $k=100$ we have $r=s=32$. The word $1^{29}5239$, with $29$ initial ones, is minimal forbidden. Indeed, for $A=1^{29}523$ and $d=9$, the quantities in Theorem~\ref{thm:classes} satisfy $u<T/10$, $B>0.99T$ and $0.10T<(10B+9M)\bmod 10T<0.11T$.
\end{remark}

\subsection{Completing an admissible configuration}

\begin{lemma}\label{lem:coverbits}
For each $h\ge0$ there is $b(h)$ such that for every $t\ge b(h)$ the zero-free words of length $t$ represent every residue modulo $2^{t+h}$.
\end{lemma}
\begin{proof}
Coverage at one length $t$ implies coverage at length $t+1$ for the same $h$. Choose a units digit $d\in\{1,\ldots,9\}$ of the target parity. For target $T$, the remaining word must represent $((T-d)/2)5^{-1}\pmod{2^{t+h}}$. Coverage at length one holds for $h=0,1,2$ since $1,\ldots,9$ represent every residue modulo eight.

Suppose coverage holds at length $b$ with parameter $h$. Choose $\ell$ with $5^\ell>2^{b+h+1}$ and put $\Delta=2^{\ell+b+h}<10^\ell/2$. Write $\Delta=\sum_{i<\ell}\delta_i10^i$ with $-5\le\delta_i\le5$. Such sums fill the integer interval from $-5(10^\ell-1)/9$ to $5(10^\ell-1)/9$, by induction on $\ell$. Given $T$, construct a word $V$ congruent to $T$ modulo $2^\ell$ for which $V$ and $V+\Delta$ are both zero-free $\ell$-digit words. At place $i$ there are at least four consecutive choices for the digit $d_i$ for which $d_i$ and $d_i+\delta_i$ belong to $\{1,\ldots,9\}$. Because $10^i/2^i$ is odd, the choice of parity fixes the next binary bit. The chosen digits of $V+\Delta$ require no carries.

By the hypothesis at length $b$, choose a zero-free $b$-digit $A$ so that $V+10^\ell A$ agrees with $T$ modulo $2^{\ell+b+h}$. If the next bit differs, replace $V$ by $V+\Delta$. Both choices give zero-free words of length $\ell+b$, and they differ by $2^{\ell+b+h}$. This establishes coverage for $h+1$ and completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:realize}]
We call $2^N$ the ancestor and $2^{N+k}$ its descendant. With $M=2^k$, we build the ending of the ancestor from right to left. Suppose the bottom $t$ ancestor digits form an integer $a$ divisible by $2^t$, with a zero-free output in those positions. Initially take $t=0$ and $a=0$. Let $v=\lfloor Ma/10^t\rfloor$. For the next block $p$ of width $m$ and its prescribed incoming carry $c$, choose a spacer length $\ell\ge\max(k+2,b(m+k))$. The extended ancestor ending will be $a+10^t(B+10^\ell p)$. Its required divisibility by $2^{t+\ell+m}$ amounts to
\[
 B\equiv q-10^\ell p\pmod{2^{\ell+m}},\qquad q\equiv -(a/2^t)5^{-t}\pmod{2^{\ell+m}}.
\]
By Lemma~\ref{lem:coverbits}, choose a zero-free $\ell$-digit $S$ satisfying
\[
 S\equiv v+Mq-(Mp+c)10^\ell\pmod{2^{\ell+m+k}}.
\]
Then $B=(c10^\ell+S-v)/M$ is an integer in $[0,10^\ell)$ with the required residue. Indeed $S\ge10^{\ell-1}>v$, $S<10^\ell$, and $0\le c<M$. The identity $MB+v=c10^\ell+S$ gives the spacer its zero-free output and passes the carry $c$ into $p$. All lower positions retain their digits. After the first block is added the product is even and ends in a nonzero digit, so the new ancestor ending is prime to five. Later extensions keep its units digit.

After finitely many steps the constructed ancestor ending $a$ of width $t$ is divisible by $2^t$ and prime to five. Lemma~\ref{lem:period} places it in an exponent class modulo $P_t$. Every sufficiently large member of this class realizes all the prescribed digits and carries, and its descendant $k$ doublings later has no zero throughout the completed ending.
\end{proof}

For example, the block $138$ is allowed three doublings back with carry $7$. The last six digits of $2^{1838}$ are $138944$. Multiplication by eight yields the ending $111552$ at exponent $1841$.

\subsection{Restrictions involving different doubling steps}

Write $L_i,R_i$ for the digits in two fixed adjacent columns after $i$ doublings, with $L_i$ on the left. The observations $R_0=7$, $L_1=7$, $R_2=1$ force $L_3=0$. Indeed the first doubling leaves $74$ or $75$ in the two columns. Only $75$ can lead to $R_2=1$, and the two columns must then read $51$. Its two successors are $02$ and $03$. Table~\ref{tab:observations} shows that each pair of observations occurs in these columns before a zero-free power. The first three rows omit $R_2=1$, $L_1=7$ and $R_0=7$, respectively. The last row satisfies all three conditions.

\begin{table}[htbp]
\centering
\caption{Each pair gives the sixth and fifth digits from the right of the indicated power of two, counting the units digit as the first. The first three rows end at zero-free powers $2^N$.}
\label{tab:observations}
\small
\begin{tabular}{ccccc}
\toprule
$N$ & $2^{N-3}$ & $2^{N-2}$ & $2^{N-1}$ & $2^N$ \\
\midrule
$32$ & $87$ & $74$ & $48$ & $96$ \\
$49$ & $17$ & $35$ & $71$ & $42$ \\
$77$ & $85$ & $70$ & $41$ & $83$ \\
$125$ & $37$ & $75$ & $51$ & $02$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{samepage}
\begin{theorem}\label{thm:multitime}
For every positive multiple $h$ of four, consider $h+2$ observations in two adjacent columns of the successive powers of two, given by
\[
 L_0=5,\qquad R_{3j}=9\quad(0\le j<h),\qquad R_{3h}=3.
\]
There is a choice of columns for which these observations are jointly realizable. They force $L_{3h+1}=0$. After deleting any one observation, infinitely many powers satisfy all the others in the same columns and have both endpoint digits nonzero.
\end{theorem}
\end{samepage}
\begin{proof}
Let $y\in[0,1)$ be the lower part of a power divided by the place value of $L$, so $R=\lfloor10y\rfloor$. A doubling sends $y$ to $\{2y\}$ and adds $\lfloor2y\rfloor$ to the doubled left digit. When $R=9$, the lower fractions at the first three steps are at least $0.9,0.8,0.6$, respectively, so the three carries are $111$. With carries of one the left digit cycles $5,1,3,7,5$. It is $5$ at time $3h$, and the final $3$ on its right sends a carry of zero.

Choose the lower fraction at time $3h$ in $(10/32,11/32)$. The final right digit is then $6$. Work backwards in groups of three steps using $y\mapsto(7+y)/8$, which gives the carries $111$. To remove one of the required nines use $(6+y)/8$ in that group only. Its carries are $110$, and the initial right digit in this group is below $9$. Every retained group starts with $9$ because its argument exceeds $1/5$. The single changed carry changes the final left digit by a power of two modulo ten. To remove the final $3$, take the fraction at time $3h$ in $(21/32,22/32)$ and use all the original inverse branches. The final carry is then one and the final right digit is $3$. To remove the initial $5$, start the left digit at $6$ with all carries as in the full pattern. This again changes the final left digit by a power of two.

To realize these choices, fix $t=2h+3$ and put $L$ at place value $10^t$. Each required initial interval for the lower fraction has length $1/(32\cdot8^h)$. It contains $u/5^t$ with $u$ of the same parity as the initial left digit $\ell$ and prime to five, since $5^t/(32\cdot8^h)>4$ and gaps between such integers are at most four. The word $\ell\,10^t+2^t u$ is divisible by $2^{t+1}$ and is prime to five. Lemma~\ref{lem:period} gives infinitely many starting exponents with this ending.
\end{proof}

\subsection{Overlaps inside a single power}

The value of a repeated word limits how far its repetitions can extend to the left from the units digit. Let $V$ be the value of a $j$-digit word prime to five, and form a word $W$ of $s\ge j$ digits by repeating it from the units upward and truncating. Since $(1-10^j)W\equiv V\pmod{10^s}$, Lemma~\ref{lem:period} shows that $W$ occurs in arbitrarily high powers of two exactly when $s\le\nu_2(V)$. In particular no power ends in four complete copies of a block. Its exponent would be at least $4j$ by its decimal length, whereas $0<V<10^j<2^{4j}$. For example, the 26-digit word $2^{86}$ can repeat through 86 trailing places but not through 87.

There is also a restriction when the repeated block is in the interior. Let two actual $k$-digit blocks of $2^n$ begin at offsets $i<j$ from the units and agree modulo $2^k$, with $n\ge j+k$. Write $V_i=2^n\bmod 10^i$ and $Q_i=\lfloor 2^n/10^i\rfloor$. Since $Q_i\equiv Q_j\pmod{2^k}$, multiplying by $10^j$ shows that $2^{j+k}$ divides $V_j-10^{j-i}V_i$. This difference is prime to five and has magnitude less than $10^j$. Consequently $2^k<5^j$. To attain the threshold, choose the least $j$ with $5^j>2^k$ and put $V=2^{j+k}<10^j$. The preceding criterion allows us to repeat its $j$-digit word through $j+k$ places. The two $k$-digit blocks at offsets $0$ and $j$ then coincide.

\section{Digits immediately above a prescribed ending}\label{sec:extensions}

Number positions from one at the units. An offset $i$ in Section~\ref{sec:doubling} is position $i+1$. This section studies the digits just above a fixed final block, first along the exponents that keep the block and then along arbitrary arithmetic progressions of exponents.

\begin{proposition}\label{prop:two-more}
Fix an attainable ending $S$ of width $m\ge1$ for powers with exponent at least $m$. Inspect the powers in its exponent class modulo $P_m$ in order. Among every $25$ consecutive members whose exponents are at least $4(m+2)$, the next two digits above $S$ run exactly once through the two-digit words $b\in[0,99]$ in the class
\[
 r\equiv -S/2^m\pmod 4.
\]
For $r=0,1,2,3$, respectively, exactly $7,3,7,2$ of these powers have a zero in one of those two positions.
\end{proposition}
\begin{proof}
Since $P_{m+2}=25P_m$, a full cycle in the progression visits all lifts of $S$ once, by Lemma~\ref{lem:period}. They have the form $S+10^m b$. Divisibility by $2^{m+2}$ gives $S/2^m+5^mb\equiv0\pmod4$, and $5^m\equiv1\pmod4$. All these lifts are prime to five because $S$ is. The exponent cutoff ensures genuine digits throughout. Counting the words with both digits nonzero in the four classes gives $18,22,18,23$ out of $25$.
\end{proof}

For the configuration $138944\longmapsto111552$ just constructed, the descendant exponents $1841+12500t$ retain the ending and the ancestor retains the block and its carry. Here $r=1$. The two digits immediately above $111552$ contain zero precisely when they are $01$, $05$ or $09$. In the first cycle those pairs occur at exponents $164341$, $114341$ and $64341$, respectively. Higher positions are unrestricted by this two-digit test.

\subsection{Arbitrary arithmetic progressions}
\begin{theorem}\label{th:ap}
For all integers $a\ge0$ and $d\ge1$, at least one of the powers $2^{a+td}$, $0\le t<25$, contains a decimal zero.
\end{theorem}
\begin{proof}
Put $q=4/\gcd(d,4)$ and $v=1+\vfive(d)$. Then $\vfive(2^{qd}-1)=v$ by lifting from $2^4=16$. In each residue class of $t$ modulo $q$, let $w$ be the last $v$ digits of $2^{a+td}$ once $a+td\ge v$. This word is fixed by Lemma~\ref{lem:period} since $P_v\mid qd$. It is a multiple of $2^v$ coprime to five. In a cycle of $5^m$ members of this class, $2^{a+td}$ modulo $5^{v+m}$ takes every lift of its fixed unit modulo $5^v$. Indeed $2^{qd}$ has order $5^m$ modulo $5^{v+m}$. Write the corresponding ending as $w+10^v b$ with $0\le b<10^m$. Divisibility by $2^{v+m}$ fixes one residue of $b$ modulo $2^m$. Therefore each of the $5^m$ possible values of $b$ occurs exactly once. For $m\ge1$ the whole ending consists of actual digits as soon as $a+td\ge4(v+m-1)$, since $16^{v+m-1}>10^{v+m-1}$.

For $q=1$ use $m=2$. In the four residue classes modulo 4 among the two-digit words 00 through 99, the respective numbers of zero-free words are 18, 22, 18 and 23. Thus any $24$ consecutive indices with $a+td\ge4(v+1)$ include a zero in one of positions $v+1,v+2$.

For $q=2$ or 4 take $m=1$. The group of units modulo $5^v$ is cyclic and $2^{qd/2}\equiv-1\pmod {5^v}$. Two classes of indices differing by $q/2$ have low words $w$ and $10^v-w$. Negation modulo $10^{v+1}$ maps the five lifts over one to the five over the other. As $w\ne0$, their leading digits are paired by $b\mapsto9-b$. The five lifts over a single word give either all even digits or all odd digits. Consequently one of the two classes contains a zero lift. Any $5q\le20$ consecutive indices with $a+td\ge4v$ cover a whole period and have a zero at place $v+1$.

It remains to fit these cycles into the first $25$ indices. If $q=2$ or $4$, then $d\ge 5^{v-1}\ge v$, so the $20$ indices $t=4,\ldots,23$ all satisfy $a+td\ge4v$. If $q=1$, write $d=4s$. For $s\ge2$ we have $s\ge v+1$, since either $v=1$ or $s\ge5^{v-1}\ge v+1$. Thus $t=1,\ldots,24$ all satisfy $a+td\ge4(v+1)$. The same holds for $d=4$ and $a\ge4$. For $d=4$ and $0\le a\le3$, take $t=5$. The four powers are
\[
 2^{20}=1048576,\quad 2^{21}=2097152,\quad 2^{22}=4194304,\quad 2^{23}=8388608 .\qedhere
\]
\end{proof}

\begin{corollary}[Decimal words on arithmetic progressions]\label{cor:universal}
Fix integers $h\ge1$, $a\ge0$ and $d\ge1$. Put $m=\lceil h\log_5 10\rceil$ and $v=1+\vfive(d)$. For each of the $10^h$ decimal words of length $h$, there is an integer $0\le t<20\cdot10^h$ for which the word occupies positions $v+m-h+1,\ldots,v+m$ from the right in $2^{a+td}$. The word may begin with zeros. All $h$ positions are actual digits of the power. In particular every arithmetic progression of $X\ge200$ nonnegative exponents with positive step contains an exponent $n$ such that $2^n$ has at least $\lfloor\log_{10}(X/20)\rfloor$ consecutive decimal zeros.
\end{corollary}
\begin{proof}
In a cycle of $5^m$ members of one of the classes modulo $q$ from Theorem~\ref{th:ap}, the $m$-digit block $b$ runs through a residue class modulo $2^m$. Each fixed word in its top $h$ digits selects an interval of $10^{m-h}$ integers. This interval contains either $\lfloor5^m/10^h\rfloor$ or $\lceil5^m/10^h\rceil$ values of $b$. Both are positive. Choose $q5^m$ consecutive indices starting at $4(m+1)$. Then $a+td\ge 4(v+m)$, since $v\le d$. Here $h+1\le m\le2h$ and $5^m<5\cdot10^h$. The positive difference $5\cdot10^h-5^m$ is divisible by $5^{h+1}$ and hence is at least $m+1$. Thus $4(m+1)+q5^m\le20\cdot10^h$ and all the indices fit. Realizing all $10^h$ words at a common position requires at least $10^h$ powers in any sample.
\end{proof}

The trailing-digit period for consecutive powers is already recorded in \emph{HAKMEM}, Item 57 \cite{HAK}. The argument above tracks the valuation of an arbitrary common difference. Let $n_0=a+4(m+1)d$ and let $w$ be the ending of length $v$ at $n_0$. For any admissible $b$ in the target word interval, put $W=w+10^v b$. For $z\ge0$, the exponent $n_0+qd z$ realizes $W$ precisely when
\[
 (2^{qd})^z\equiv W2^{-n_0}\pmod {5^{v+m}} .
\]
Each successive base-five digit of $z$ is uniquely determined by lifting this congruence one power of five, since $\vfive((2^{qd})^{5^i}-1)=v+i$. For instance, with $a=87$ and $d=1$, the power at $n=52\,533\,170\,623$ ends in $690000000000196608$, with ten zeros in positions $7$ through $16$.

\begin{corollary}\label{cor:apcount}
For $X\ge2$, the number of integers $q2^{a+dt}$ with $0\le t<X$ and no decimal zero is $O(X^{0.93454})$. The implied constant is absolute for all integers $q\ge1$, $a\ge0$ and $d\ge1$.
\end{corollary}
\begin{proof}
A multiplier divisible by five gives a units zero at every positive exponent. Otherwise multiply the residues in the proof of Theorem~\ref{th:ap} by $q$. On each of the $4/\gcd(4,d)$ index classes the last $v=1+\nu_5(d)$ digits are fixed after stabilization. The next $m=\lceil\log_5X\rceil$ digits still run through one residue class modulo $2^m$ in each cycle of $5^m$ terms, since multiplication by $q$ permutes the lifts modulo $5^{v+m}$. Indices with $a+dt<4(v+m)$ contribute $O(1+m)$ uniformly, as $v\le d$. Each remaining component occupies at most one cycle. At most $\sup_z f_m(z)\ll\lambda^m$ words in the component have all $m$ digits nonzero, by Certificate~\ref{cert:lambda}. Now $\log_5\lambda<0.93454$.
\end{proof}

\begin{samepage}
\section{A sharp suffix test for polynomial exponents}\label{sec:polynomial}

For an integer $d\ge1$, let $K(d)$ be the least $K$ such that for every sufficiently large integer $a$ and every $0\le r\le3$, one of the last $K$ decimal digits of $2^{4a^d+r}$ is zero. Put $K(d)=\infty$ when no such $K$ exists. Decimal positions in this section are numbered from one at the units.

\begin{theorem}\label{thm:poly}
The least testing width is
\[
 K(d)=
 \begin{cases}
 13,&100\mid d,\\
 39,&4\nmid d\ \text{and}\ 5^{37}\mid d,\\
 \infty,&\text{otherwise}.
 \end{cases}
\]
In each finite case the bound holds for every $a\ge2$ and is attained by arbitrarily large $a$. In particular $100$ is the smallest degree admitting a fixed test.
\end{theorem}
\end{samepage}
\begin{proof}
To vary $a$ while keeping some trailing digits fixed, we first describe how the ending of $2^{4u+r}$ depends on $u$. For $u\in\mathbb Z_5$ define the stable ending $\mathcal W_j(u,r)$ to be the unique word of width $j$ divisible by $2^j$ and congruent to $2^r16^u$ modulo $5^j$. The exponent $u$ on the right is read modulo $5^{j-1}$. These endings agree under truncation by Lemma~\ref{lem:period}, and for an ordinary integer $u\ge0$ give the residue of $2^{4u+r}$ once $4u+r\ge j$. Above a fixed ending $\mathcal W_j$, the next $m$ digits range over the words $b\in[0,10^m)$ in one residue class modulo $2^m$. Indeed $2^{j+m}\mid \mathcal W_j+10^j b$ fixes that class, and the $5^m$ lifts of $u$ give distinct words. In particular at least four of the five next digits are nonzero.

Put $s=1+\nu_5(d)$. Every unit in $\mathbb Z_5$ is a product of a fourth root of unity and an element of $1+5\mathbb Z_5$. To see this at each finite precision, lift the four simple roots of $x^4-1$ modulo five and divide by the root with the correct residue. The element $6$ generates the principal units modulo every $5^m$ since $\nu_5(6^{5^i}-1)=i+1$. Thus the $d$th powers of units fill the whole classes $z+5^s\mathbb Z_5$, with centers the $d$th powers of $1,-1,\iota,-\iota$, where $\iota^2=-1$ and $\iota\equiv2\pmod5$. Every finite residue in these classes is attained by $a^d$ for arbitrarily large positive integers $a$.

For a fixed $r$, all $u\in z+5^s\mathbb Z_5$ give the same last $s+1$ digits. Let $b(z,r)$ be the number of digits to the right of the first zero encountered from the units in the stable ending at $z$. Thus the zero is at position $b(z,r)+1$. When $s\ge b(z,r)$ the class forces this zero. When $s<b(z,r)$ the common ending is zero-free, and the one-digit lifting rule extends it to a zero-free ending of any greater length in the same class. Table~\ref{tab:centers} gives the values needed for both cases.

\begin{table}[htbp]
\centering
\caption{Each entry $b(z,r)$ counts the consecutive nonzero digits at the right end of the $39$-digit word congruent to $0$ modulo $2^{39}$ and to $2^r16^z$ modulo $5^{39}$. Here $\iota^2=-1$ and $\iota\equiv2\pmod5$.}
\label{tab:centers}
\small
\begin{tabular}{crrrr}
\toprule
$z\backslash r$ & $0$ & $1$ & $2$ & $3$ \\
\midrule
$1$ & $2$ & $2$ & $2$ & $3$ \\
$-1$ & $38$ & $9$ & $9$ & $9$ \\
$\iota$ & $5$ & $10$ & $10$ & $12$ \\
$-\iota$ & $18$ & $6$ & $22$ & $22$ \\
\bottomrule
\end{tabular}
\end{table}

The entries follow from the Chinese remainder theorem. Modulo $p=5^{38}$ the root $\iota$ is represented by $i=41831634154208781861608307$, since $i^2\equiv-1\pmod p$ and $i\equiv2\pmod5$. For $z=1,-1,i,-i$ the corresponding word is
\[
 \mathcal W_{39}(z,r)=2^{39}\big(2^r16^{z\bmod p}(2^{39})^{-1}\bmod 5^{39}\big).
\]
For instance, the width-39 word for $(-1,0)$ is
$068993187243336251412983983755111694336$. Its other 38 digits are nonzero.

If $4\mid d$, only the center $1$ occurs. All four residues $r$ are covered exactly when $s\ge3$, or $25\mid d$. If $4\nmid d$ the center $-1$ occurs and all centers are covered exactly when $s\ge38$, or $5^{37}\mid d$. The entry $b(-1,0)=38$ shows that width $39$ is necessary in this second case. Below the applicable threshold the corresponding class admits arbitrarily long zero-free endings, so $K(d)=\infty$.

It remains to consider bases divisible by five in the finite cases. Both have $d\ge100$, so $a^d\equiv0\pmod{5^{12}}$. The integer
\[
 C=81\,787\,109\,376=1+67\cdot5^{13}=2^{13}\cdot9\,983\,778
\]
gives $\mathcal W_{13}(a^d,r)=2^r C$. Each of these four numbers is below $10^{12}$, so place 13 is zero. For $r=1$ the last twelve digits are $163574218752$ and are all nonzero. This gives sharpness in the first case, while all unit bases there already have a zero within four places. Even at $a=2$ in either finite case the powers have more than 39 ordinary decimal digits.
\end{proof}

When $K(d)=\infty$, we can prescribe leading and interior digits independently while extending a zero-free ending. The next result gives the length of the words we can prescribe as the range of $a$ grows.

\begin{corollary}\label{cor:polyprescribe}
Fix $d$ with $K(d)=\infty$. There are $c_d>0$ and $r\in\{0,3\}$ such that for every sufficiently large $A$ the following holds with $k=\lfloor c_d\log A\rfloor$. Given any $k$-digit leading word $U$ (first digit nonzero) and any $k$-digit word $V$, some integer $a\in[A,2A]$ has $2^{4a^d+r}$ beginning with $U$, its first zero from the right at place $k+2$, and $V$ in places $2k+3$ through $3k+2$ read from left to right. At the same time $a^d$ has $k$ consecutive ones in base five.
\end{corollary}
\begin{proof}
Choose the center $1$ with $r=3$ if $4\mid d$, and $-1$ with $r=0$ otherwise. Extend its fixed nonzero word to $k$ nonzero digits. For the next two digits take $01$ through $09$ in the required class modulo four. This puts the first zero at place $k+2$. For the next $2k$ digits the prescribed upper word $V$ selects an interval of $10^k$ possible values. Its length exceeds $2^{2k}$, so it contains a member of the required binary class. This fixes $u_0\bmod 5^{3k+1}$ in the chosen coset. Take $0\le u_0<5^{3k+1}$ and prescribe
\[
 a^d\equiv u_0+5^{3k+1}(5^k-1)/4\pmod Q,\qquad Q=5^{4k+1}.
\]
The term $(5^k-1)/4$ has $k$ digits equal to one in base five. Since the $d$th powers fill the chosen class, some residue $a_0\bmod Q$ realizes this choice.

Put $\vartheta=\log_{10}2$. The lower bound for two logarithms of Baker and W\"ustholz~\cite{BW} gives $\|m\vartheta\|\ge c m^{-\mu}$ for integers $m\ge1$, some $\mu\ge1$ and $c>0$, since $m\log2-\ell\log10\ne0$. Let $\sigma=1/(8d\mu)$ and $\delta=\sigma/2^d$. For $Q\le T^\sigma$, the fractional parts of $\vartheta(4(a_0+Qt)^d+r)$ over any $T$ consecutive $t$ have interval discrepancy $O_d(T^{-\delta})$, uniformly in $a_0$ and the starting point. To prove this bound, take a positive harmonic $h\le R=\lfloor T^\sigma\rfloor$ and difference the phase $d-1$ times with shifts $1\le b_j\le R$. The linear coefficient becomes $m\vartheta$ with $m=4d!\,hQ^d\prod b_j\ll_d T^{2d\sigma}$. The normalized linear sum on the remaining interval is $O_d(m^\mu/T)=O_d(T^{-3/4})$. At each preceding step van der Corput's inequality bounds the square of a normalized sum by $O(R^{-1})$ plus a constant times the maximum normalized correlation over the permitted shifts. This gives $O_d(T^{-\sigma/2^{d-1}})$ for the initial sum. For $d=1$ the linear bound applies directly. The Erd\H{o}s--Tur\'an inequality with cutoff $R$ gives the asserted discrepancy after absorbing the harmonic logarithm.

Here $T=A/Q+O(1)$. Choose $c_d$ small enough that $Q\le A^{\sigma/3}$ and $c_d\log 10<\delta/4$. Then $T\ge A^{1/2}$ and $Q\le T^\sigma$ for large $A$. The mantissa interval of a leading word of value $w$ has length $\log_{10}(1+1/w)\ge 10^{-k}/\log 10$, which exceeds the discrepancy. Some member of the class in $[A,2A]$ has the required leading word. Its decimal length also exceeds $4k+2$, so all specified positions are disjoint ordinary digits.
\end{proof}

\begin{corollary}\label{cor:critical}
Let $P\in\mathbb Z[x]$ have positive degree and positive leading coefficient. Suppose $P(x)$ is an ordinary nonnegative integer for every $x\in\mathbb Z_5$ with $P'(x)=0$. Fix $r\in\{0,1,2,3\}$. Either a fixed number of trailing digits forces a zero in $2^{4P(a)+r}$ for all sufficiently large $a$, or all four conclusions of Corollary~\ref{cor:polyprescribe} hold with $P(a)$ in place of $a^d$ and a constant depending on $P$.
\end{corollary}
\begin{proof}
If every fixed test fails, the sets of $x\in\mathbb Z_5$ for which $\mathcal W_j(P(x),r)$ is zero-free are nonempty, nested and closed. By compactness some $x$ belongs to all of them. We show that this $x$ cannot be a critical point of $P$. At a critical point write $P(x)=m\ge0$. If $e=4m+r\ge2$, then the width $\lfloor e\log_{10}2\rfloor+2\le e$ includes a padding zero in its stable ending. For $e=0,1$ the integer $C$ in Theorem~\ref{thm:poly} supplies a stable zero within 13 places. Therefore $P'(x)\ne0$.

Set $v=\nu_5(P'(x))$, $s=2v+1$, and take an integer $a_0\equiv x\pmod{5^s}$. Expansion gives
\[
 P(a_0+5^{v+1}y)=P(a_0)+5^s(cy+5R(y)),\qquad
 c=P'(a_0)/5^v,\quad R\in\mathbb Z[y].
\]
The difference of two values of $cy+5R(y)$ is the difference of the arguments times a five-adic unit. Hence this map permutes all finite residue rings modulo powers of five. Every lift of $P(x)\bmod 5^s$ is attainable, and its common ending is zero-free. Apply the construction in Corollary~\ref{cor:polyprescribe}. Its differenced linear coefficient gains only the fixed leading coefficient of $P$.
\end{proof}

\subsection{Restrictions on the exponent of a zero-free power}
Let $w_5(u)$ count nonzero base-five digits and let $\log^*_2 x$ be the number of iterations of $\log_2$ needed to reach a value at most one. For every $n\ge1$,
\begin{equation}\label{eq:sparse}
 2^n\ \text{zero-free}\quad\Longrightarrow\quad
 w_5(\lfloor n/4\rfloor)\ge\log^*_2 n-4 .
\end{equation}
Write $n=4u+r$ with $0\le r<4$ and build the partial exponent $e$ from $r$ by adding the nonzero base-five digits of $u$ from right to left, with their factor of four. Set $D(e)=\lfloor e\log_{10}2\rfloor+1$. As in the preceding proof, the first stable zero of $2^e$ has index at most $D(e)$ for $e\ge2$ and at most $12$ for $e=0,1$, using indices from zero. If the next nonzero base-five digit is at index $i$, we have $n\equiv e\pmod{4\cdot5^i}$. Any stable zero of index at most $i$ persists at an ordinary digit of $2^n$, because $n\ge4\cdot5^i$ and $2^{4\cdot5^i}>10^{i+1}$. Thus $i<D(e)$ for $e\ge2$ and $i<12$ otherwise. For $e\ge20$ the next exponent is at most
\[
 e+16\cdot5^{D(e)-1}\le e+16\cdot2^{3e/4}\le 2^e .
\]
For $e<20$ it is at most $20+16\cdot 5^{11}<2^{32}$. Iterating from $T_0=32$, $T_{j+1}=2^{T_j}$ gives $n\le T_{w_5(u)}$, proving \eqref{eq:sparse}. Ullberg obtains restrictions on the ternary weight of exceptional exponents in the base-three problem~\cite{ullbergsparse}.

\begin{proposition}[Finite exclusions for sparse exponents]\label{prop:sparse}
If $n>86$ and $2^n$ is zero-free, $u=\lfloor n/4\rfloor$ has at least six nonzero base-five digits. It has at least four runs of constant nonzero digits in base five, at least three in base 25, and at least three in base 125. A change between unequal nonzero digits starts a new run.
\end{proposition}
\begin{proof}
Write $n=4u+r$ with $0\le r<4$. Let $B=5^p$ and let $\sigma(a)$ count either the nonzero digits of $a$ in base $B$ or the runs of equal nonzero digits in that base. For a bound $h$ on $\sigma$, consider the finite sets
\[
 S_i=\{(a,r): 0\le a<B^i,\ 0\le r<4,\ \sigma(a)\le h,\ \mathcal W_{pi+1}(a,r)\in\Sw_{pi+1}\}.
\]
The word $\mathcal W_{pi+1}(u,r)$ depends only on $u\bmod B^i$. Also, deleting high digits cannot increase $\sigma$. Thus if $\sigma(u)\le h$ and $2^n$ is zero-free, then $(u\bmod B^i,r)$ belongs to $S_i$ whenever $n\ge4(pi+1)$.

We have $S_0=\{(0,r):0\le r<4\}$. Every pair in $S_{i+1}$ has the form $(a+dB^i,r)$ for a unique $(a,r)\in S_i$ and $0\le d<B$. The weight increases by one when $d\ne0$. The run count increases by one when $d\ne0$ and $d$ differs from the digit immediately below it, taken as zero for $i=0$. With $j=p(i+1)+1$ the new ending satisfies
\[
 \mathcal W_j(a+dB^i,r)\equiv 16^{dB^i}\mathcal W_j(a,r)\pmod{10^j}.
\]
Only the top $p$ digits of this word are new. We keep an extension if $\sigma(a+dB^i)\le h$ and the $p$ new digits are all nonzero. Since each extension has a unique predecessor, counting these extensions gives $N_{i+1}=|S_{i+1}|$ without duplication. Table~\ref{tab:sparse} gives the counts up to the first index $i_*$ with $N_{i_*}=0$.

\begin{table}[htbp]
\centering
\caption{For $B=5^p$, $N_i$ counts pairs $(a,r)$ with $0\le a<B^i$, $0\le r<4$ and $\sigma(a)\le h$ whose stable ending $\mathcal W_{pi+1}(a,r)$ has no zero. The statistic $\sigma$ counts nonzero base-$B$ digits (weight) or maximal runs of equal nonzero digits (runs). The first $i$ with $N_i=0$ is $i_*$.}
\label{tab:sparse}
\small
\begin{tabular}{lrrrrrrrr}
\toprule
$\sigma$ & $B$ & $h$ & $N_{60/p}$ & $N_{120/p}$ & $N_{180/p}$ & $i_*$ & $N_{i_*-1}$ & $N_{i_*}$ \\
\midrule
weight & $5$ & $5$ & $15\,625\,752$ & $472\,541$ & $2\,755$ & $261$ & $1$ & $0$ \\
runs & $5$ & $3$ & $13\,769\,596$ & $900\,354$ & $7\,780$ & $291$ & $1$ & $0$ \\
runs & $25$ & $2$ & $54\,794$ & $537$ & $1$ & $92$ & $1$ & $0$ \\
runs & $125$ & $2$ & $336\,377$ & $6\,746$ & $44$ & $81$ & $1$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

In each row $pi_*+1\le292$. If $n\ge4\cdot292$ and $\sigma(\lfloor n/4\rfloor)\le h$, a zero-free $2^n$ would yield a pair in the empty set $S_{i_*}$. For $0\le n<4\cdot292$, the full decimal expansions give precisely the zero-free powers listed in Section~\ref{sec:numerics}.
\end{proof}

\section{Typical digits given a decimal ending}\label{sec:conditional}

We study the distribution of digits to the left of a prescribed ending whose length grows with the number of exponents. The estimates hold for each attainable ending, including the zero-free endings supplied by Theorem~\ref{thm:realize}.

Fix $0<\kappa<1$ and put $L=\log_5 X$, $k=\lfloor\kappa L\rfloor$ and $P_k=4\cdot5^{k-1}$. Let $I$ be an interval of $X$ consecutive nonnegative exponents. For a residue $a$ modulo $P_k$, write
\[
 \mathcal P=\{n\in I:n\equiv a\pmod {P_k}\},\qquad M=|\mathcal P|.
\]
For $n\ge k$, fixing the word $2^n\bmod 10^k$ is equivalent to fixing the class of $n$ modulo $P_k$, by Lemma~\ref{lem:period}. For $n\ge4k$ the word consists of $k$ actual digits. The estimates are uniform in $I$ and $a$. Constants may depend on $\kappa$, the word length and the prescribed tolerance. We count positions from one at the units digit.

For a fixed integer $b$ coprime to a prime $p$, Fuchs~\cite[Theorem~3]{Fuchs} obtained the expected block counts on average over $b^1,\ldots,b^N$ in base $p$, at positions up to $(\log_p N)^{3/2-\epsilon}$. We study decimal digits at comparable depths and bound the fraction of individual powers in each class $\mathcal P$ whose word frequencies depart from those of independent uniform digits.

\begin{theorem}\label{th:window}
Fix $0<\kappa<1$, a word length $d\ge1$ and a tolerance $0<\delta<1$. There are positive constants $A_0,c,C$ such that the following holds for all sufficiently large $X$ and $A_0\le A\le\sqrt L$. Put $J=\lfloor AL\rfloor$. Except for a fraction at most
\[
 C J\exp(-c L/A^2)
\]
of $\mathcal P$, each decimal word of length $d$ occurs in positions $J+1$ through $2J$ of $2^n$ with frequency within $\delta$ of $10^{-d}$. Frequencies use all $J-d+1$ starting positions, including overlaps. Short powers without the required positions can be counted as exceptions.
\end{theorem}

\begin{corollary}\label{cor:bulk}
Fix $d$ and $\delta$ as in Theorem~\ref{th:window}. Let $0<\epsilon<1/2$ and $J=\lfloor L^{3/2-\epsilon}\rfloor$. Outside a fraction $O(\exp(-c' L^{2\epsilon}))$ of each class $\mathcal P$, each decimal word of length $d$ has frequency within $\delta$ of $10^{-d}$ among the $J-d+1$ starting positions in the last $J$ digits of $2^n$. In particular, for $d=1$ the number of zeros in these digits lies between $(1/10-\delta)J$ and $(1/10+\delta)J$ outside this exceptional set.
\end{corollary}
\begin{corollary}\label{cor:power}
There is $c_\kappa>0$ such that for every fixed $B\ge0$, the fraction in $\mathcal P$ with at most $B\log_5 X$ zeros in the entire decimal expansion is $O_{\kappa,B}(X^{-c_\kappa/(1+B)^2})$. The same bound on the fraction holds for any nonempty union of these classes.
\end{corollary}

\subsection{An exponential sum on one progression}
Write $e_m(z)=\exp(2\pi i z/m)$, taking residues for a $5$-adic integer when $m$ is a power of five. We may discard exponents below $8J$ when treating positions up to $2J$, since $2^4>10$. In any class this removes at most $1+8J/P_k=O(1)$ exponents. The remaining consecutive progression has $M'\asymp_\kappa X^{1-\kappa}$ members. Write $n=n_0+P_k h$, $0\le h<M'$, and put $g=2^{P_k}$. The lifting formula gives $\vfive(g-1)=k$.

The growing valuation $\vfive(g-1)$ matters in the exponential sum estimate. Korobov studied sums with prime-power periods~\cite{Kor}, and Kerr, M\'erai and Shparlinski used the Korobov--Vinogradov method for digits of Mersenne numbers in prime bases~\cite{KMS}. In the proof below we average over a square of side $P=5^s$, where $s=\lfloor(1-\kappa)L/4\rfloor$. The last term $Nq^{8G}$ in \cite[Proposition~2.7]{KMS}, with $N=P$, $q=5$ and $G=k$, becomes $5^{8k}/P$ after division by $P^2$. For $\kappa\ge1/33$ this term does not tend to zero. We use the polynomial expansion of $g^{xy}$ on the square to obtain a bound for the full range $0<\kappa<1$.

\begin{lemma}\label{lem:sum}
Uniformly for $J/2\le\gamma\le 2J$, $5\nmid u$, and sufficiently large $A_0=A_0(\kappa)$, one has
\[
 \frac{1}{M'}\left|\sum_{h=0}^{M'-1}e_{5^\gamma}(u g^h)\right|
 \ll_\kappa \exp(-c_\kappa L/A^2).
\]
\end{lemma}
\begin{proof}
Shifting the $h$ interval by each product $xy$, $1\le x,y\le P$, changes its normalized sum by at most $2P^2/M'$. Averaging and then taking the absolute value bounds the left side by this error plus
\[
 \sup_{5\nmid u'} P^{-2}\left|\sum_{x,y=1}^{P}e_{5^\gamma}(u' g^{xy})\right| .
\]
Indeed $u'=u g^h$ for each fixed $h$ before the supremum. The boundary error is $O_\kappa(X^{-(1-\kappa)/2})$.

In $\mathbb Z_5$ put $\ell=\log g$. The convergent logarithm and exponential on $1+5\mathbb Z_5$ and $5\mathbb Z_5$ give $\vfive(\ell)=k$ and $g^z=\exp(z\ell)$ for integers $z\ge0$. Legendre's bound $\vfive(t!)\le t/4$ shows that the terms after degree $D=\lceil\gamma/(k-1/4)\rceil$ vanish modulo $5^\gamma$. The coefficient of $(xy)^t$ in the resulting ordinary real phase is a rational with reduced denominator
\[
 q_t=5^{\max(0,\gamma-kt+\vfive(t!))},\qquad 1\le t\le D.
\]
The term of degree zero gives a constant phase. These denominators belong to the coefficients of the polynomial and apply throughout the summation square, including points where $5\mid xy$. Here $D\asymp_\kappa A$. Choose the degrees in
\[
 \frac{\gamma}{k+5s/4}\le t\le \frac{\gamma}{k+3s/4}.
\]
After increasing $A_0$, this interval contains $\gg_\kappa D$ integers, all $\gg_\kappa D$ and at most $D$. Their denominators satisfy $P^{t/2}\le q_t\le P^{3t/2}$, by $0\le\vfive(t!)/t\le 1/4$. Thus for some $b=b(\kappa)>0$
\[
 \prod_{t=1}^D\min(1,q_t^{-1/2}+P^{-t}q_t^{1/2})\le P^{-bD^2}.
\]
Each displayed degree contributes at most $2P^{-t/4}\le P^{-t/5}$ for sufficiently large $X$.

Let $N_{r,D}(P)$ count the solutions of the Vinogradov system of degrees $1,\ldots,D$ with $r$ variables on each side in $[1,P]$. For any fixed $b>0$, Ford's Theorem~3 \cite{Ford} gives, with $r=\lceil C_b D^2\rceil$ and a sufficiently large fixed $C_b$,
\[
 N_{r,D}(P)\le \exp(O_b(D^3\log(D+2)))\,
 P^{2r-D(D+1)/2+bD^2/4}.
\]
Indeed the deficit in that theorem is $(3/8)D^2\exp(1/2-2r/D^2+1.7/D)$, and its upper limit for $r/D^2$ tends to infinity with $D$. Increase $A_0(\kappa)$ to meet the degree and moment hypotheses even when $A$ is fixed.

Apply the double-polynomial inequality of Kerr, M\'erai and Shparlinski \cite[Lemma~2.5]{KMS}, using the exact rational coefficient at each degree. For the unnormalized double sum $T$, $Q=\max q_t\le 5^\gamma$, it gives
\begin{align*}
 (|T|/P^2)^{2r^2}
 &\le (64r^2\log(3Q))^{D/2} N_{r,D}(P)P^{-2r+D(D+1)/2}\\[-2pt]
 &\hspace{12mm}\cdot\prod_{t=1}^D\min(1,q_t^{-1/2}+P^{-t}q_t^{1/2}).
\end{align*}
The logarithm of all prefactors besides powers of $P$ is $O_\kappa(D^3\log(D+2)+D\log(\gamma+2))=o(D^2\log P)$ uniformly for $A_0\le A\le\sqrt L$. The right side is at most $P^{-bD^2/2}$. Taking the $2r^2$-th root and using $\log P\asymp_\kappa L$ proves the lemma.
\end{proof}

\subsection{From one decimal position to words in an individual power}
For $J\le j\le2J$ put $y_{n,j}=\{2^n/10^j\}$. Since $n\ge 8J$, harmonic $m\ge1$ of $y_{n,j}$ has phase $e_{5^\gamma}(u g^h)$ with $\gamma=j-\vfive(m)$ and $u=(m/5^{\vfive(m)})2^{n_0-j}$ a unit. In the Erd\H{o}s--Tur\'an inequality take $1\le m\le H=\max(1,\lfloor\exp(\eta L/A^2)\rfloor)$, where $\eta>0$ is a sufficiently small constant depending on $\kappa$. Then $\vfive(m)\le\log_5 H\le J/2$ after increasing $A_0$. Lemma~\ref{lem:sum}, the harmonic sum and $1/(H+1)$ bound the discrepancy on intervals in $[0,1)$ by
\[
 O_\kappa(\exp(-c_1 L/A^2)).
\]
This is uniform in $j$, the start of $I$, and the prescribed ending.

Let $b_0=\lfloor c_2 L/A^2\rfloor$ with $c_2>0$ small enough that $c_2\log 10<c_1/2$. We may assume $b_0$ exceeds any required constant depending on $d,\delta$. Otherwise $L/A^2$ is bounded, so the exceptional fraction bound in Theorem~\ref{th:window} exceeds one for large $X$. Divide the $J$ positions into consecutive blocks of lengths $m$ between $b_0/2$ and $b_0$, up to unit rounding, using $\lceil J/b_0\rceil$ blocks with lengths differing by at most one. Each word in positions $j-m+1,\ldots,j$ corresponds to an interval of length $10^{-m}$ for $y_{n,j}$. For any collection of such words, the probability of membership under a uniform choice of the remaining exponents differs from that under independent uniform digits by $O(10^m\exp(-c_1 L/A^2))$.

In a block of independent uniform digits, the count of a specified $d$-digit word has mean $(m-d+1)10^{-d}$. Changing one digit affects at most $d$ occurrences. By the bounded-differences inequality, the probability of a deviation of at least $\delta m/4$ is at most $2\exp(-c_{d,\delta}m)$. Sum over the $10^d$ words and over the blocks. At most $(d-1)(\lceil J/b_0\rceil-1)$ occurrences cross a block boundary, while the difference between the sums of the separate denominators and $J-d+1$ is the same quantity. For sufficiently large $b_0$ these boundary errors lie within the tolerance. The discarded $O(1)$ exponents per progression are absorbed by the claimed bound. This proves Theorem~\ref{th:window}.

For Corollary~\ref{cor:bulk}, cover the last $J$ positions, down to a fixed small fraction of $J$, by a bounded number of dyadic windows. Successive endpoints can use integer floors, leaving at most one digit per junction. Choose the fraction small compared with the tolerance, apply the theorem with half the tolerance on each window, and absorb the polynomial factors into the exponential. The remaining initial positions and the bounded number of crossing words have the required total error.

For Corollary~\ref{cor:power}, choose $A$ equal to $A_0+25(B+1)$ and apply Theorem~\ref{th:window} to the single digit zero with tolerance $1/20$. Outside the exceptional set, each power then has at least $J/20>BL$ zeros for large $X$. For fixed $A$, the factor $J$ is absorbed by reducing $c_\kappa$. Summing the classwise estimate proves the assertion for their union.

\subsection{Joint digits, Gaussian fluctuations and longest zero runs}
For this subsection fix $0<\epsilon<1/2$, put $J=\lfloor L^{3/2-\epsilon}\rfloor$ and $U=L^{2\epsilon}$. Take the uniform probability on $\mathcal P$. Assign any digit values to the $O(1)$ short powers discarded earlier. Their probability is $O(X^{-(1-\kappa)})$, which can be included in all bounds below, even after taking any fixed moment. We call positions $J+1,\ldots,2J$ the remote window.

\begin{theorem}\label{th:joint}
For some $c_3,c_4>0$, any $r\le c_3 U/\log L$ distinct digit positions in the window have joint distribution within $O(\exp(-c_4 U))$ in total variation of $r$ independent uniform decimal digits. The estimate holds uniformly over the positions, $I$ and the prescribed ending.
\end{theorem}
\begin{proof}
Fix a candidate digit at each of the selected positions $p_i$ and put $p_* = \max_i p_i$. Write $f_i$ for the indicator of its interval of length $1/10$ on the unit circle. Use $H=\lfloor\exp(\eta U)\rfloor$ for a sufficiently small fixed $\eta>0$. Convolve each $f_i$ with the positive Fej\'er kernel $F_H$ of integral one and degree $H-1$, giving $0\le f_i*F_H\le1$. Outside distance $H^{-1/2}$ from its endpoints, the pointwise error is $O(H^{-1/2})$, since the kernel's mass outside that distance is $O(H^{-1/2})$. The single-position discrepancy bounds the probability of the endpoint neighborhoods by $O(H^{-1/2}+\exp(-c_1 U))$ for the exponent sample. The same smoothing estimate holds under uniform Lebesgue measure. Telescoping the product gives a combined error of $O(r(H^{-1/2}+\exp(-c_1 U)))$.

For comparison put $y$ uniform on the circle. The variables determined by $f_i(10^{p_*-p_i}y)$ are independent digit tests at distinct positions of a uniform decimal expansion. The corresponding sample for the progression uses $y=y_{n,p_*}$. On multiplying the smoothed Fourier series, a tuple of harmonics $|h_i|<H$ contributes at frequency
\[
 m=\sum_{i=1}^{r} h_i 10^{p_*-p_i}.
\]
All terms with $m=0$ agree in the two models. For a nonzero frequency the elementary bound $|m|\le rH10^{p_*-J}$ gives
\[
 p_*-\vfive(m)\ge (2-\log_5 10)J-\log_5(rH)>J/2
\]
for sufficiently large $X$, since $2-\log_5 10>1/2$ and $U=o(J)$. The upper conductor bound is $2J$. Lemma~\ref{lem:sum} therefore bounds its sample average by $O(\exp(-c_5 U))$, while its Lebesgue average vanishes. The Fourier coefficients of each smoothed interval indicator have absolute sum $O(1+\log H)$ by the ordinary interval Fourier formula. Summing over all harmonic tuples costs at most $(C(1+\log H))^r$. Summing the resulting absolute probability difference over the $10^r$ candidate words still gives $O(\exp(-c_4 U))$ if $c_3$ is sufficiently small. This proves the total variation bound.
\end{proof}

\begin{corollary}\label{cor:gaussian}
Let $Y$ count the zeros in the remote window and $p=1/10$. For each fixed integer $m\ge1$, its $m$-th moment about $Jp$ differs from that of $\operatorname{Bin}(J,p)$ by $O_m(J^m\exp(-c_4 U))$. In particular,
\[
 \mathbb E[(Y-Jp)^4]=3J^2p^2(1-p)^2+Jp(1-p)\{1-6p(1-p)\}+o(1),
 \qquad \frac{Y-Jp}{\sqrt{Jp(1-p)}}\ \Longrightarrow\ \mathcal N(0,1).
\]
\end{corollary}
\begin{proof}
Expand the $m$-th power of the sum of centered digit indicators. Each of its $J^m$ terms, of absolute value at most one, uses at most $m$ distinct positions. Theorem~\ref{th:joint} compares that term with the independent model. The displayed fourth moment is the ordinary binomial fourth central moment. Convergence of all standardized moments implies the distributional limit since the Gaussian law is determined by its moments. All errors are uniform in the chosen class.
\end{proof}

\begin{corollary}\label{cor:runs}
Let $R$ be the length of the longest consecutive string of zeros in the remote window. For integer $t$ with $J10^{-t}$ in any fixed compact subinterval of $(0,\infty)$,
\[
 \mathbb P(R<t)=\exp\big(-\tfrac9{10}J10^{-t}\big)+o(1)
\]
uniformly over the exponent intervals and ending classes.
\end{corollary}
\begin{proof}
Count starts of sequences of at least $t$ zeros whose preceding digit in the window is nonzero. A start at the first position needs no preceding digit. Write $V$ for this count so that $R<t$ is the event $V=0$. Along any subsequence with $(1-p)Jp^t\to\Lambda$, compare the fixed factorial moments of $V$ with those under independent uniform digits. Each ordered tuple of $m$ distinct starts tests at most $m(t+1)=O_m(\log J)$ positions. Its probability error is $O(\exp(-c_4 U))$ by Theorem~\ref{th:joint}. Summing over at most $J^m$ choices gives $o(1)$.

Under independent uniform digits, two starts at distance at most $t$ are incompatible. Tuples omitting the first position and with larger spacings have probability $((1-p)p^t)^m$. Their number is $J^m+O_m(tJ^{m-1})$. Compatible tuples using the first position have total contribution $O_m(J^{m-1}p^{mt})=o(1)$. Thus the factorial moments converge to $\Lambda^m$, giving a Poisson limit and $\mathbb P(V=0)\to e^{-\Lambda}$. Compactness of the allowed values of $J10^{-t}$ gives the stated uniform formula.
\end{proof}

\begin{corollary}\label{cor:completionstats}
Take any one ancestor ending supplied by Theorem~\ref{thm:realize} at a fixed doubling depth, and write $S$ for its descendant ending of width $m$. In every interval of $X$ consecutive descendant exponents above the fixed length cutoff, consider the powers retaining that completion. The zero frequency in positions $J+1,\ldots,2J$ is within any fixed positive tolerance of $1/10$ outside a fraction $O(\exp(-c L^{2\epsilon}))$, where $J=\lfloor L^{3/2-\epsilon}\rfloor$. This holds separately for each of the $25$ possible two-digit extensions in Proposition~\ref{prop:two-more}. In each group the standardized zero count also has the Gaussian limit of Corollary~\ref{cor:gaussian}.
\end{corollary}
\begin{proof}
A completed ancestor ending fixes one exponent class modulo $P_m$. Translating exponents by the doubling depth gives the class for $S$. Translation is a bijection on classes, so every sufficiently large exponent with ending $S$ has the required ancestor. Prescribing one of the $25$ extensions fixes a class modulo $P_{m+2}$. For large $X$, $k=\lfloor\kappa L\rfloor\ge m+2$ and $P_{m+2}$ divides $P_k$. The sample in each group is therefore a union of classes from Theorem~\ref{th:window}. Their individual error bounds are uniform, so their size-weighted average has the same bound. With $A=L^{1/2-\epsilon}$ the factor $J$ is absorbed by reducing $c$. The same averaging preserves the uniform moment estimates of Corollary~\ref{cor:gaussian}. At the level of exponent classes the argument applies also to varying $m$ whenever $m+2\le k$.
\end{proof}

\begin{corollary}\label{cor:blockgap}
Put $w=\lfloor(\log_5 X)^{5/4}/40\rfloor$. In any interval of $X$ consecutive positive block lengths, the number of lengths $b$ for which a power of two with at most $b+w$ decimal digits contains $b$ consecutive nonzero digits is $O(X\exp(-c\sqrt{\log X}))$.
\end{corollary}
\begin{proof}
For block lengths in $[D,D+X)$, a power counted for some $b$ has length between $D$ and $D+X+w$ and at most $w$ zeros in its entire expansion. The length formula $\lfloor n\log_{10}2\rfloor+1$ puts all its exponents in one interval of at most $5X$ consecutive nonnegative integers for large $X$, uniformly in $D$. Enlarge it to $5X$ exponents. Apply Corollary~\ref{cor:bulk} with $\epsilon=1/4$ and tolerance $1/20$, and sum over all ending classes. Except for $O(X\exp(-c_0\sqrt{\log X}))$ exponents there are more than $w$ zeros in the tested window alone. Each exceptional exponent accounts for at most $w+1$ block lengths. This factor is absorbed by reducing $c_0$.
\end{proof}

\section{Exceptional real multipliers}\label{sec:real}

For a real multiplier $t>0$, set $v_n(t)=\lfloor t2^n\rfloor$. We consider three sets of multipliers. A multiplier belongs to $F$ if $v_n(t)$ is zero-free for infinitely many $n$. It belongs to $G$ if both $v_n(t)$ and $v_{n+1}(t)$ are zero-free for infinitely many $n$. For $H$ we require the entire decimal expansion of $t2^n$, including its fractional digits, to omit zero for infinitely many $n$. At a terminating expansion we use the representation ending in zeros.

\begin{samepage}
\begin{theorem}\label{thm:realsets}
With $b=(9+\sqrt{65})/2$ one has
\[
 \dim_{\rm H}F=\log_{10}9,\qquad
 \dim_{\rm H}G=\log_{10}b,\qquad
 \dim_{\rm H}H\le \log_{10}(237870/29349)=0.908746\ldots .
\]
The two equalities continue to hold if $n$ is restricted to any given infinite arithmetic progression.
\end{theorem}
\end{samepage}

\begin{proof}[Integer parts]
The integer $v_{n+1}$ equals $2v_n$ or $2v_n+1$. The units digit of $2v_n$ is even, so adding one affects only the units. Any pair $51,52,53,54$ in $v_n$ therefore forces a zero at the position of its $5$ in both possible successors. There are $9^m$ zero-free words of length $m$ for $v_n$. If $v_{n+1}$ must also be zero-free, the word for $v_n$ must avoid all four pairs. Grouping the words according to whether the last digit differs from $5$ or equals $5$ gives the transition matrix
\[
 \begin{pmatrix}8&1\\4&1\end{pmatrix}.
\]
Its characteristic polynomial is $x^2-9x+4$, with larger root $b$. Thus the number of zero-free $m$-digit words avoiding the four pairs is bounded above and below by constant multiples of $b^m$. For $0<t\le B$ the integer $v_n$ has at most $n\log_{10}2+O_B(1)$ digits. Each admissible value covers a $t$-interval of length $2^{-n}$. Summing the $s$-powers of these lengths over $n$ converges for $s>\log_{10}9$ or $s>\log_{10}b$, respectively. Taking a countable union over $B$ gives the upper bounds.

For the converse, set $m(n)=\lfloor n\log_{10}2\rfloor$ and $a(n)=2^n/10^{m(n)}$. The irrationality of $\log_{10}2$ makes $a(n)$ dense in $[1,10]$ on every infinite arithmetic progression, even after deleting finitely many terms. Inside $(1,2)$ choose a nested sequence of nondegenerate closed intervals with left endpoints $a(n_i)$, strictly increasing $n_i$ in the given progression, and lengths at most $10^{-m(n_i)}/100$. At each step choose the new left endpoint in the interior of the previous interval and the new interval strictly inside it. Their common point $A$ satisfies $0<A-a(n_i)\le10^{-m(n_i)}/100$ for each $i$.

Let $y=1.d_1d_2\ldots$ have only nonzero fractional digits and put $t=y/A$. Discard the countable set where $y$ or $2y$ terminates. For $n=n_i$ and $m=m(n)$ we have
\[
 0<10^m y-t2^n=10^m(y/A)(A-a(n))<0.02 .
\]
As the fractional tail of $10^m y$ is at least $1/9$, $v_n$ equals the corresponding prefix of $y$. Restricting its digits to avoid the four pairs also makes $2y$ zero-free. In fact the carry into a digit is one precisely when the next digit is at least five, so a nonzero digit could produce zero only at a $5$ followed by a digit below five. The integer digit of $2y$ is $2$ or $3$. Doubling the error gives less than $0.04<1/9$, so $v_{n+1}$ is the corresponding prefix of $2y$.

The unrestricted set of $y$ has dimension $\log_{10}9$ by the measure assigning each digit equal weight. For the restricted set use the positive right eigenvector $h$ of the nine-digit transition matrix with eigenvalue $b$, constant on each of the two states above. From digit $d$ give each allowed transition to $e$ probability $h(e)/(b h(d))$. These factors telescope, so every length-$m$ digit interval has measure at most $C b^{-m}$. An interval of length at most $10^{-m}$ meets at most three such digit intervals. The mass distribution bound gives dimension at least $\log_{10}b$. Prefix counts give the reverse bound. Removing countably many endpoints and scaling by $1/A$ preserve these dimensions.
\end{proof}

\begin{proof}[Full decimal expansions]
For $t\in H$, infinitely many exponents give a zero-free decimal expansion of $t2^n$. Two such exponents $n,n+k$, with $k>0$, lie in the same class modulo $12500$. Then $M=2^k\equiv109376\pmod{10^6}$, since $4\cdot5^5=12500$ is the order of $2$ modulo $5^6$ and $2^6\mid M$. Fix such a pair and write $x$ for the fractional part of $t2^n$. The fractional digits of both $x$ and $Mx$ are zero-free.

Let $f_j(c)$ count the zero-free $j$-digit words whose $j$ output digits under multiplication by $M$, with incoming carry $c$, are zero-free. It is periodic in $c$ with period $10^j$ and depends on $M$ only modulo $10^j$. Removing the units digit gives $f_0=1$ and
\[
 f_{j+1}(c)=
 \sum_{\substack{1\le d\le9\\10\nmid Md+c}}
 f_j\bigl(\lfloor(Md+c)/10\rfloor\bigr).
\]
For $1\le j\le6$ we may replace $M$ by $109376$. Let $c_j$ be the least carry in $[0,10^j)$ maximizing $f_j(c)/f_{j-1}(c)$. Table~\ref{tab:ratios} gives the maximizing carries and the two counts. For each $j$ the recurrence tests $0\le c<10^j$, reducing the argument of $f_{j-1}$ modulo $10^{j-1}$.

\begin{table}[htbp]
\centering
\caption{For $M=109376$, $f_j(c)$ counts zero-free $j$-digit words whose last $j$ digits after multiplication by $M$ and addition of $c$ are zero-free. Each $c_j$ is the least carry in $[0,10^j)$ maximizing $f_j(c)/f_{j-1}(c)$.}
\label{tab:ratios}
\small
\begin{tabular}{crrrrrr}
\toprule
$j$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ \\
\midrule
$c_j$ & $1$ & $23$ & $375$ & $4378$ & $71858$ & $359392$ \\
$f_{j-1}(c_j)$ & $1$ & $9$ & $75$ & $459$ & $3638$ & $29349$ \\
$f_j(c_j)$ & $9$ & $77$ & $616$ & $3739$ & $29526$ & $237870$ \\
\bottomrule
\end{tabular}
\end{table}

Thus $f_6\le R f_5$ for $R=237870/29349$. Positivity of the recursion gives $f_j(c)\le C R^j$ for all $c$ and $j\ge5$. A prefix of $j$ fractional digits of $x$ has an incoming carry between $0$ and $M-1$ from the unobserved tail. Thus $O(MR^j)$ intervals of length $10^{-j}$ cover all possible prefixes for this fixed pair of exponents. The bound $\log_{10}R$ follows for $x$, and hence for $t$ by taking a countable union over $n,k$ and integer parts. Terminating cases have dimension zero.
\end{proof}

\pagebreak[3]
Lagarias determined the dimension of the analogue of $F$ for the truncated real model in base three~\cite[Theorem~1.3]{lagarias}. Iuzhakov reports dimension zero for an untruncated real ternary exceptional set~\cite{iuzhakov}. Both the base and the omitted digit differ in our problem. For $G$, the four forbidden pairs arise from the carry in a single doubling, as in Section~\ref{sec:doubling}.

We can also restrict the binary digits of $t$. Let $K$ be the set of $t\in[0,1)$ whose binary expansions have no adjacent ones, using the terminating expansion at dyadic rationals. The binary integers with this restriction have mass dimension $d_2=\log_2((1+\sqrt5)/2)$ by the Fibonacci recurrence. For the decimal condition, let $d_{10}$ denote the mass dimension of the set of integers represented by the allowed words, together with zero. The word counts above give $d_{10}=\log_{10}9$ for $F$ and $d_{10}=\log_{10}b$ for $G$.

Each integer set is closed under deleting either outer digit in its own base. Since $2$ and $10$ are multiplicatively independent, we can apply the integer intersection theorem of Glasscock, Moreira and Richter~\cite[Theorem~B]{GMR}. For any $\delta>0$, the number of integers below $Y$ in both sets is $O_\delta(Y^{\max(0,d_2+d_{10}-1)+\delta})$. Apply this bound with $Y=2^n$ to the possible binary prefixes $v_n$ of $t$. Covering by intervals of length $2^{-n}$ as above gives
\[
 \dim_{\rm H}(F\cap K)\le d_2+\log_{10}9-1,\qquad
 \dim_{\rm H}(G\cap K)\le d_2+\log_{10}b-1.
\]

\section{Numerical verification}\label{sec:numerics}

Among the exponents $0\le n\le10^{13}$, exactly the following $36$ give a zero-free power of two.
\begin{gather*}
0,1,2,3,4,5,6,7,8,9,13,14,15,16,18,19,24,25,27,28,31,32,33,34,\\
35,36,37,39,49,51,67,72,76,77,81,86.
\end{gather*}
For every other exponent in this range, let $z(n)$ be the position of the rightmost zero of $2^n$, counting the units digit as position one. The largest value of $z(n)$ is $309$, first attained at $n=7\,879\,942\,137\,257$.

We examined the full decimal expansion for $0\le n<1536$. For $1536\le n\le10^{13}$ we first tested the last $128$ digits. To see why a longer ending suffices for the remaining exponents, write $s_k(n)$ for the $k$-digit word representing $2^n\bmod 10^k$. For $n\ge k$, divisibility by $2^k$ and reduction modulo $5^k$ give
\[
 s_k(n)=2^n\bmod 10^k=2^k\bigl(2^{n-k}\bmod 5^k\bigr).
\]
Since $2^4>10$, the last $k$ digits are all present whenever $n\ge4k$. In particular, both $s_{128}(n)$ and $s_{384}(n)$ consist of actual digits throughout $1536\le n\le10^{13}$. Exactly $15\,422\,492$ exponents in this range have a zero-free $s_{128}(n)$. In each case $s_{384}(n)$ contains a zero. Thus every exponent in the range gives a power with a decimal zero.

Two independent enumerations agreed on all counts and extrema. One examined single digits and used $384$ digits for the longer test. The other examined pairs of digits, using the full power for the longer test if $n<1920$ and the last $480$ digits if $n\ge1920$.

\pagebreak[3]
The ten intervals in Table~\ref{tab:intervals} partition the positive exponents through $10^{13}$. In each interval we count the exponents that require the longer test and record how far from the right the first zero can occur.

\begin{table}[htbp]
\centering
\caption{For $(j-1)10^{12}<n\le j10^{12}$, $A_j$ counts exponents $n\ge1536$ with no zero in the last $128$ digits of $2^n$. Among powers in the interval containing a zero, $Z_j$ is the largest position of the rightmost zero, counting the units digit as position one. The least exponent attaining $Z_j$ is $n_j$.}
\label{tab:intervals}
\small
\begin{tabular}{rrrr@{\qquad}rrrr}
\toprule
$j$ & $A_j$ & $Z_j$ & $n_j$ & $j$ & $A_j$ & $Z_j$ & $n_j$ \\
\midrule
$1$ & $1\,543\,088$ & $269$ & $292\,471\,797\,694$ & $6$ & $1\,540\,328$ & $271$ & $5\,459\,058\,382\,853$ \\
$2$ & $1\,543\,585$ & $268$ & $1\,644\,648\,299\,695$ & $7$ & $1\,541\,749$ & $259$ & $6\,702\,024\,336\,385$ \\
$3$ & $1\,541\,392$ & $276$ & $2\,721\,291\,084\,584$ & $8$ & $1\,541\,488$ & $309$ & $7\,879\,942\,137\,257$ \\
$4$ & $1\,544\,899$ & $251$ & $3\,669\,239\,341\,399$ & $9$ & $1\,541\,058$ & $252$ & $8\,469\,420\,543\,857$ \\
$5$ & $1\,541\,528$ & $262$ & $4\,935\,377\,965\,676$ & $10$ & $1\,543\,377$ & $263$ & $9\,904\,713\,696\,821$ \\
\bottomrule
\end{tabular}
\end{table}

Radcliffe reports a search through $10^{10}$ in OEIS A007377~\cite{oeis}. The maximum through $2.5\cdot10^9$ is $218$, first attained at $781\,717\,865$, in agreement with MathWorld~\cite{mathworld}. The OEIS record tables~\cite{oeisrecords} count from zero at the units digit, so their index $249$ at $103\,233\,492\,954$ corresponds to $z(n)=250$, and our maximum corresponds to index $308$. Saye uses related suffix tests for the base-three expansions of powers of two~\cite{saye}.

\section{Open questions}

Theorem~\ref{thm:width} bounds the length of a minimal forbidden block at a fixed doubling depth. Theorem~\ref{thm:multitime} gives obstructions with arbitrarily many essential observations across different steps. Can one prove that some obstruction must occur in the doubling history of each sufficiently large power? Theorem~\ref{thm:realize} explains why a finite list of allowed blocks can still occur in actual powers when the blocks are sufficiently separated.

The estimates for a prescribed ending leave a related question. Even when the fraction of zero-free powers in each ending class tends to zero, individual zero-free powers may remain. Can one exclude all such exponents above a fixed bound?

Other open problems include the optimal growth of the covering length $b(h)$ in Lemma~\ref{lem:coverbits}, a classification of the least testing width for general polynomial families beyond Corollary~\ref{cor:critical}, and the exact Hausdorff dimension of $H$ in Theorem~\ref{thm:realsets}.

\appendix
\section{Finite bounds for the digit operators}\label{app:certs}

Certificates~\ref{cert:rho} and~\ref{cert:eta} follow from the same comparison. Let $T$ be an order-preserving, positively homogeneous map on the nonnegative vectors indexed by a finite set. For any strictly positive vector $w$, induction gives
\[
 T^m\mathbf1\le \frac{w}{\min w}\,R_T(w)^m,\qquad
 R_T(w)=\max_x\frac{(Tw)(x)}{w(x)} .
\]
For both operators we define the vectors by taking ceilings coordinatewise, with
\[
 D=10^7,\qquad w_0=D\mathbf1,\qquad w_{r+1}=\left\lceil \tfrac{10}{17}T w_r\right\rceil .
\]

\subsection{A common bound for the kernel}
Write $C(x)=1+2\sum_{d=1}^4\cos(2\pi d x)$, so $K=|C|$. Since $|C''|\le240\pi^2<2369$, the error of linear interpolation on an interval of length $1/(10N)$ is at most $2369/(800N^2)$. Taking absolute values bounds $K$ by the chord through the endpoint values of $K$ plus the same error.

Let $\pi_*=3.14159265359$ and write $\langle x\rangle$ for $x$ reduced to $[-1/2,1/2)$. Put
\[
 P(y)=\sum_{\ell=0}^{10}\frac{(-1)^\ell y^{2\ell}}{(2\ell)!},\qquad
 \widetilde C(x)=1+2\sum_{d=1}^4 P(2\pi_*\langle dx\rangle).
\]
Since $|\pi_*-\pi|<10^{-12}$, Taylor's theorem bounds the error in each cosine by $10^{-12}+3.15^{22}/22!$. Hence $|\widetilde C(x)-C(x)|<10^{-9}$. Define
\[
 B_N(j)=\frac{1}{D}\left\lceil D\left(
 \left|\widetilde C\left(\frac{j}{10N}\right)\right|+10^{-9}+\frac{2369}{800N^2}\right)\right\rceil
 \qquad(0\le j\le10N).
\]
For $t=(i+y)/N$, $0\le i<N$ an integer and $0\le y<1$, put $j_h=hN+i$ and $i_h=\lfloor j_h/10\rfloor$. Then $(h+t)/10$ belongs to the interval $[i_h/N,(i_h+1)/N)$ and
\[
 K\left(\frac{h+t}{10}\right)\le (1-y)B_N(j_h)+yB_N(j_h+1).
\]
Since $y$ is common to all ten digits, the larger of the two endpoint sums bounds the whole sum.

\subsection{The unrestricted digit sum}
For Certificate~\ref{cert:rho} take $N=256$ and
\[
 (Tw)(i)=\max_{\epsilon\in\{0,1\}}\frac1{10}
 \sum_{h=0}^9 B_N(j_h+\epsilon)w(i_h).
\]
The preceding bound gives $(Lg)(t)\le (Tw)(i)$ when $g$ takes the value $w(i)$ on the $i$th interval. For $r=3$ the $256$ ratios give
\[
 \min w_3=12\,218\,817,\qquad \max w_3=13\,538\,153,\qquad
 R_T(w_3)=\frac{8909962702174}{4848737890625}<1.8377 .
\]
Thus $w_3$ defines the required step function.

\subsection{The affine digit sum}
Removing the units digits $d$ of the word and $h$ of the frequency gives
\[
 F_{m+1}(v,\alpha_0,\beta,t)=
 \sum_{\substack{d\in\Dg,\ d\equiv v\ (2)\\
                  0\le h<10,\ h\equiv\alpha_0-\beta d\ (5)}}
 \frac{K((h+t)/10)}{10}\,
 F_m\left(\frac{v-d}{10},\frac{\alpha_0-\beta d-h}{10},\beta,\frac{h+t}{10}\right).
\]
In particular the slope $\beta$ is unchanged. Fix $\beta\equiv b\pmod{5^{p+1}}$ and retain the residues $u=v\bmod 2^k$, $a=\alpha_0\bmod 5^p$ and the interval $i$ of $t$. Write $\alpha_0\equiv a+\ell 5^p\pmod{5^{p+1}}$ with $0\le\ell<5$. For a pair of digits in the sum put
\[
 a'=\frac{a+\ell 5^p-bd-h}{10}\bmod 5^p,\qquad
 U_d(u)=\left\{0\le u'<2^k:\ u'\equiv\frac{u-d}{10}\pmod{2^{k-1}}\right\}.
\]
The first residue is determined, whereas the next binary residue has two possible lifts. The resulting upper bound is the operator
\[
 (Tw)(u,a,i)=\max_{\substack{0\le\ell<5\\\epsilon\in\{0,1\}}}
 \frac1{10}
 \sum_{\substack{d\in\Dg,\ d\equiv u\ (2)\\0\le h<10,\ h\equiv a-bd\ (5)}}
 B_N(j_h+\epsilon)\max_{u'\in U_d(u)} w(u',a',i_h).
\]
Indeed the maxima include the actual lifts of both residues, and the endpoint bound applies to each sum. Induction from $F_0=1$ gives $F_m(v,\alpha_0,\beta,t)\le (T^m\mathbf1)(u,a,i)$.

By the sign symmetry of Section~\ref{sec:certs}, the $250$ integers $1\le b\le312$ with $5\nmid b$ represent all unit classes modulo $625$ up to sign. Of these classes, the ten with representatives $13,\ 39,\ 78,\ 117,\ 156,\ 166,\ 234,\ 254,\ 293,\ 306$ are partitioned into their five lifts each modulo $3125$. Among the resulting $50$ classes, those with representatives $293,\ 1416,\ 2168,\ 2181,\ 2539$ are in turn partitioned into their five lifts each modulo $15625$. This gives $240+45+25=310$ disjoint classes up to sign.

Table~\ref{tab:affine} gives bounds for each class $\beta\equiv b\pmod{5^{p+1}}$ in this partition. For each $b$ there is an $r\le r_*$ with $R_T(w_r)\le R_*$ and $\max w_r/\min w_r\le C_*$. The bounds follow by integer comparison, since $D B_N(j)$ and the coordinates of $w_r$ are integers.

\begin{table}[htbp]
\centering
\caption{Bounds for the $310$ slope classes $\beta\equiv\pm b\pmod{5^{p+1}}$ of the affine digit operator $T$. With $k$ binary digits and $N$ equal subintervals of $[0,1)$, each class admits an iterate $r\le r_*$ with $Tw_r\le R_*w_r$ and $\max w_r/\min w_r\le C_*$. Counts in the column for $b$ refer to the unlisted classes at the same $p$.}
\label{tab:affine}
\small
\begin{tabular}{clrrrrr}
\toprule
$p$ & $b$ & $k$ & $N$ & $r_*$ & $R_*$ & $C_*$ \\
\midrule
$3$ & $\begin{array}{@{}l@{}}26,43,82,86,164,168,172,\\176,204,207,226,257,312\end{array}$ & $6$ & $128$ & $11$ & $1.697770$ & $3.672$ \\[2pt]
$3$ & $153,273,294$ & $7$ & $128$ & $9$ & $1.697771$ & $3.400$ \\
$3$ & $\text{other }224$ & $5$ & $64$ & $12$ & $1.697794$ & $3.648$ \\
\midrule
$4$ & $918,2793$ & $6$ & $128$ & $10$ & $1.697147$ & $4.160$ \\
$4$ & $879,1543,1888$ & $7$ & $128$ & $11$ & $1.697778$ & $4.196$ \\
$4$ & $\text{other }40$ & $6$ & $64$ & $8$ & $1.697778$ & $4.081$ \\
\midrule
$5$ & $13916$ & $7$ & $128$ & $7$ & $1.694876$ & $3.751$ \\
$5$ & $14668$ & $6$ & $1024$ & $11$ & $1.697781$ & $4.428$ \\
$5$ & $\text{other }23$ & $6$ & $128$ & $9$ & $1.697760$ & $4.602$ \\
\bottomrule
\end{tabular}
\end{table}

In every class $R_*\le1.6978$ and $C_*\le4.602$. The initial comparison with $T^m\mathbf1$ proves Certificate~\ref{cert:eta}.

\subsection{The logarithmic inequalities}
For $x>0$ put $z=(x-1)/(x+1)$. Bounding the tail of the series for $\log((1+z)/(1-z))$ by a geometric series gives
\[
 \left|\log x-2\sum_{i=0}^{41}\frac{z^{2i+1}}{2i+1}\right|
 \le\frac{2|z|^{85}}{85(1-z^2)} .
\]
Applied to $\alpha$, $5$, $5\eta$ and $g$, this yields
\[
 0.90976587<\theta_1<0.90976588,\qquad
 0.90970426<\theta_2<0.90970427 .
\]

\paragraph{Use of generative AI.}
We used generative AI systems to develop and review the proof and to
write the Lean formalization. We directed the search, checked the proof
and take full responsibility for the manuscript.

\par\bigskip
{\small\noindent Bogdan Dumitru\\
Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
\textit{Email address:} \href{mailto:bogdan.dumitru@fmi.unibuc.ro}{\nolinkurl{bogdan.dumitru@fmi.unibuc.ro}}\par}
\end{document}